\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=15pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,xcolor,fancyhdr,microtype}
\usepackage{hyperref}
\definecolor{ink}{RGB}{23,44,72}
\definecolor{sea}{RGB}{0,92,106}
\hypersetup{pdftitle={Single crossing of sublevel volumes after infimal projection for every real power above two},pdfauthor={Atsuo Sadahiro},colorlinks=true,citecolor=sea,urlcolor=sea,linkcolor=sea,bookmarksnumbered=true}
\fancypagestyle{opening}{\fancyhead{}}
\newcommand{\sect}[1]{\section[#1]{\color{ink}\sffamily #1}}
\newcommand{\partsec}[1]{\subsection[#1]{\sffamily\color{ink}#1}}
\newcommand{\subt}[1]{\par\medskip\noindent{\sffamily\bfseries\color{sea}#1}\par\nobreak}
\newcommand{\R}{\mathbb R}
\newcommand{\A}{A_*}
\newcommand{\E}{e_\infty}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\logm}{\log m}
\newcommand{\eps}{\varepsilon}
\newcommand{\V}{\mathcal V}
\newcommand{\U}{\mathcal U}
\newcommand{\Ts}{T_{\boldsymbol P}}
\newcommand{\es}{e_{\boldsymbol P}}
\newcommand{\sg}{\operatorname{sgn}}
\newcommand{\br}[1]{\left\langle #1\right\rangle}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\begin{document}
\thispagestyle{opening}
\noindent{\sffamily\small\color{sea}\bfseries COMPUTATIONAL ANALYSIS\hfill PREPRINT \enspace v1.0.0}\par
\vspace{4mm}
{\sffamily\bfseries\color{ink}\fontsize{21}{25}\selectfont\noindent
Single crossing of sublevel volumes\\
after infimal projection for every\\
real power above two\par}
\medskip
\noindent{\large Atsuo Sadahiro}\hfill 16 December 2026\par
\noindent{\color{sea}\rule{\linewidth}{.65pt}}
\begin{abstract}
\noindent
We compare the sublevel area of $x^2+w^2+|y|^p+|x+y+\sqrt e\,w|^p$ minimized over $w$ with that of $x^2+2|y|^p$. For every real $p>2$, the squared coupling $e$ that equalizes the areas increases strictly from $1$ to $(2^{2/p}-1)^{-1}$ as the budget ranges over $(0,\infty)$. We bound its derivative with respect to the logarithm of the rescaled budget. The computer-assisted proof combines cancellations in a boundary integral, interval bounds and analytic estimates at unbounded scales and powers. A response inequality preserves the unique transverse crossing when common separable costs are added one coordinate at a time. Each cost may be a positive mixture of absolute powers between $2$ and $32/5$. Every addition delays the crossing. A quartic example gives opposite volume comparisons in two and four dimensions at the same budget. For general strictly convex costs we exhibit a single crossing that becomes three after adding one square.
\end{abstract}
\par
\sect{The comparison problem}\label{sec:intro}
\noindent
An eliminated variable can reduce the cost of a large residual, but the residual also couples two coordinates that are separate in the reference model. Which effect dominates as the available budget grows? For real $p>2$ and squared coupling $e=\eta^2\ge0$, define
\begin{equation}\label{eq:model}
 E_e(x,y)=\min_{w\in\R}\{x^2+w^2+|y|^p+|x+y+\sqrt e\,w|^p\},
 \qquad E_*(x,y)=x^2+2|y|^p .
\end{equation}
Write $V(t,e)=|\{E_e\le t\}|$ and $U(t)=|\{E_*\le t\}|$ for Lebesgue areas. Only $(x,y)$ are measured. At zero coupling the term $|x+y|^p$ remains, so $U$ is a distinct reference.
For $p=4$, Sadahiro~\cite[Thm.~2.8]{P3} found a unique matching coupling at each fixed budget. We reverse the question. If the coupling is fixed, how many budgets give equal areas? Even a continuous matching curve with known endpoint limits could turn back. We prove that it increases strictly and give a lower bound on its slope for all $p>2$.

At $p=4$, $t=1$ and $e=11/8$, the area falls more than $0.1445\%$ below its reference. After adding two squares, the four-dimensional volume exceeds its reference by more than $0.1269\%$. Section~\ref{sec:example} gives a short certificate of the reversal. Appendix~\ref{app:slices} proves these sharper figures.
\par\medskip
\noindent{\small\textbf{Scope.} Two arithmetic implementations check the bounded powers using shared reductions and parameter covers. The response inequality and the counterexample have analytic proofs.}
\newpage
\partsec{Main results}
\noindent Set
\[
 \alpha=\tfrac12+\tfrac1p,\qquad \beta=\tfrac12-\tfrac1p,\qquad
 m=t^\beta,\qquad \nu=\frac{p}{p-1},\qquad \E=(2^{2/p}-1)^{-1}.
\]
A dot denotes differentiation with respect to $\log m$ at fixed $p$.
\begin{theorem}[Planar threshold]\label{th:main}
For every real $p>2$, the equation $V(t,e)=U(t)$ defines a unique $e=e_0(m;p)$. This function is a strictly increasing $C^1$ bijection from $(0,\infty)$ onto $(1,\E)$, with
\begin{equation}\label{eq:rate}
 \boxed{\quad\dot e_0>\rho_p B(m),\qquad
 \rho_p=\frac{\min\{p-2,1\}}{4096},\qquad B(m)=\min\{m^2,m^{-\nu}\}.\quad}
\end{equation}
For $1<e<\E$, the difference $V(t,e)-U(t)$ has exactly one zero $T_0(e)$ and has strictly negative $t$ derivative there. It is positive before the zero and negative afterwards. For $0\le e\le1$ it is strictly negative for every $t>0$, and for $e\ge\E$ it is strictly positive.
\end{theorem}
\noindent At $p=2$ the matrix of $E_e$ has determinant $1+2/(1+e)$, while the reference determinant is $2$. At $e=1$ the two areas then agree at every budget. The loss of a strictly positive slope at the endpoint is necessary.

For a finite list $\boldsymbol P$ of costs, add $\sum_i P_i(z_i)$ to each energy in \eqref{eq:model} and measure all the coordinates $(x,y,\boldsymbol z)$. Denote the resulting volumes by $\V_{\boldsymbol P}(t,e)$ and $\U_{\boldsymbol P}(t)$. Our principal class is
\begin{equation}\label{eq:add}
 P_i(z)=\int_{[2,32/5]} |z|^r\,\dd\mu_i(r),\qquad 0<\mu_i([2,32/5])<\infty ,
\end{equation}
with positive measures, independently chosen for each coordinate.
\begin{theorem}[Additional coordinates]\label{th:cross}
For every $p>2$ and every such list, the matching squared coupling $\es(t)$ is a $C^1$ bijection onto $(1,\E)$ with positive derivative. The signs and transverse crossing of Theorem~\ref{th:main} hold for the volume difference. Appending a coordinate strictly increases its crossing budget $\Ts(e)$ at every $1<e<\E$ and strictly decreases $\es(t)$ at every $t>0$.
\end{theorem}
\begin{theorem}[Weighted response]\label{th:all}
For all $t,e>0$, including the empty list, the function $\mathcal W=t\partial_e\V_{\boldsymbol P}$ satisfies
\begin{equation}\label{eq:response}
 \mathcal W>0,\qquad t\,\partial_t\log\mathcal W>\frac14+\frac1p .
\end{equation}
This result is analytic and independent of the planar sign computations.
\end{theorem}
\noindent The slope bound in \eqref{eq:rate} concerns the plane. A bound depending on the added cost appears in \eqref{eq:transverse}. The power range in \eqref{eq:add} is sufficient for mixtures. Section~\ref{sec:transfer} also treats individual pure powers outside this interval.

\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Squared coupling & Sign of optimized minus reference volume & Positive zeros \\ \midrule
$0\le e\le 1$ & Negative throughout & None\\
$1<e<\E$ & Positive before $\Ts$, negative after $\Ts$ & One\\
$e\ge\E$ & Positive throughout & None\\
\bottomrule
\end{tabular}
\end{center}
\newpage
\partsec{Related work and strategy}
\subt{Which threshold is being studied?}
In \cite[Example 2.7 and Theorem 2.8]{P3} the coupling is $\eta$ and the reference is $V_0t^{3/4}$. In the notation of this paper, at $p=4$ we have $U(t)=V_0t^{3/4}$ and $e_0(t^{1/4};4)=\eta_c(t)^2$. Squaring the two expansions in that theorem gives
\[
 e_0(m;4)=1+\frac{3}{14c}m^2+O(m^4)\quad(m\downarrow0),\qquad
 e_0(m;4)=1+\sqrt2+O(m^{-1})\quad(m\to\infty),
\]
where $c>0$ is the constant in \cite[eq.~(7)]{P3}. These endpoint estimates alone leave open the sign of the derivative in the interior. Theorem~\ref{th:main} controls that derivative at every scale. Section~6 of \cite{P3} also uses quadratic sections to integrate a different crossover profile. Here the question is how adding a coordinate moves the zero of a signed volume difference.

\subt{Projection and volume}
The scalar minimization is a quadratic infimal convolution of the kind studied by Moreau~\cite{Moreau}. For a positive convex homogeneous polynomial of even degree, L\^e and Nguyen-Dang~\cite{LeND} represent intrinsic volumes through averages involving infimal projections over subspaces. Lasserre~\cite{Las} uses moment matrices to approximate volumes of homogeneous polynomial sublevels. Kozhasov and Lasserre~\cite{KL} obtain complete monotonicity of volume on the cone of positive forms. Here the projection is fixed. The quadratic and $p$-power terms scale differently, and varying the budget changes both the shear and the quadratic regularization. We use the divergence theorem to isolate their low-order cancellations before bounding the integrals. For a different use of Stokes constraints in volume computation see Tacchi, Lasserre and Henrion~\cite{TLH}.

\subt{Why a single crossing can be lost}
Classical variation-diminishing results concern special convolution kernels~\cite{Sch}. For the order-two connection with log-concavity see Saumard and Wellner~\cite[Prop.~2.3]{SW}. One added square gives $K(s)=s^{-1/2}$ on $s>0$. Its translation kernel fails the order-two test since
\[
 \det\begin{pmatrix}K(2)&K(1)\\ K(3)&K(2)\end{pmatrix}
 =\frac12-\frac1{\sqrt3}<0 .
\]
Appendix~\ref{app:abel} gives a stronger obstruction within the class of convex costs. One square can turn a single crossing into three. This example also tests a zero-count assertion for the Abel operator in \cite[Thm.~2.1]{Wang}.

Quah and Strulovici~\cite[Thm.~1]{QS} give a pairwise signed-ratio condition for aggregation of single-crossing functions. We estimate the ratio of the two \emph{integrated} contributions for the given kernel. The lower growth bound in Theorem~\ref{th:all} and a bound on the decrease of $-sK'(s)/K(s)$ imply that the negative contribution grows strictly relative to the positive one. This gives the direction of the crossing and the quantitative bound \eqref{eq:transverse}.

\subt{Proof outline}
Section~\ref{sec:example} certifies a quartic reversal. Sections~\ref{sec:boundary} and~\ref{sec:planar} turn the planar question into three sign estimates. Sections~\ref{sec:response} and~\ref{sec:transfer} prove the response bound and propagate the crossing.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Power range & Main difficulty & Proof and certificate\\ \midrule
$3\le p\le32$ & Small flux relative to its integrand & Appendix~\ref{app:middle}, E63\\
$2<p\le3$ & Vanishing slope at the quadratic limit & Appendix~\ref{app:low}, E64\\
$p\ge32$ & Unbounded exponent and thin boundary arcs & Appendix~\ref{app:high}, E65\\
\bottomrule
\end{tabular}
\end{center}
\newpage
\sect{A quartic reversal certified by rational bounds}\label{sec:example}
\noindent
Here is a comparison that can be checked independently of the full slope calculation. In this section the subscript $2$ on a volume denotes the addition of $z_1^2+z_2^2$.
\begin{proposition}\label{prop:quartic}
Let $p=4$. Throughout the closed rectangle
\[
  \frac{11}{8}\le e\le\frac{25}{18},\qquad
  \frac{249}{250}\le t\le\frac{2003}{2000}
\]
one has $V(t,e)<U(t)$ and $\V_2(t,e)>\U_2(t)$. At $t=1$ the respective volume ratios are strictly below $0.998623$ and strictly above $1.001216$.
\end{proposition}
\begin{proof}
Increasing $e$ decreases the minimized cost by reducing the penalty $(x+y-q)^2/e$ for a trial residual $q$. Thus each comparison needs only one endpoint of the coupling interval. Put $C=U(1)$. Integration over the added disk and $U(t)=Ct^{3/4}$ give
\[
 \V_2(1,e)/\pi=\int_{\R^2}(1-E_e)_+\,\dd x\dd y,\qquad
 \U_2(1)/\pi=4C/7 .
\]
The following strict rational bounds are verified by \texttt{verification/quartic.py}.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Quantity & Bound\\ \midrule
$C$ & $2.939735<C<2.939994$\\
$V(1,25/18)$ & $<2.935687$\\
$\V_2(1,11/8)/\pi$ & $>1.682040$\\
\bottomrule
\end{tabular}
\end{center}
The two ratio tests use the exact rational enclosures before decimal display. We describe the bounds in detail.

\subt{Planar sectors}
Take the $512$ successive directions $d$ given by $(128,2i-128)$, $0\le i<128$, and the three successive quarter-turns of this list. Use the grid $1/S$ with $S=2^{24}$. Along each ray choose a feasible point $(a,b)=ld/S$ by integer bisection, checking the actual trial cost. For the optimized cost use a trial $c$ obtained by rounding the solution of $c+2ec^3=a+b$ toward zero on this grid by integer comparisons. Feasibility alone is needed. The triangles joining the origin to successive points are contained in the convex sublevel set.

For an outer bound, support $x^2,y^4,q^4$ at $a,b,c$ and minimize the resulting affine function of $q$ plus its quadratic penalty. Every feasible point satisfies
\[
 \ell(x,y):=(2a+4c^3)x+(4b^3+4c^3)y\le D:=1+a^2+3b^4+3c^4+4ec^6.
\]
For the reference use $\ell(x,y)=2ax+8b^3y$ and $D=1+a^2+6b^4$. For successive directions $d,d'$ the two values of the left endpoint's form are checked positive. Its half-plane bounds the sector area by
$\det(d,d')D^2/(2\ell(d)\ell(d'))$. Each upper term is rounded up in units of $S^{-2}$.

\subt{Two quadratic coordinates}
Partition $[-1,1]^2$ into $512^2$ squares. At each vertex take the same type of trial, giving an upper cost $u_i$. Convexity bounds the cost inside each square by the bilinear interpolation of its four upper costs. The contribution to the integral of the positive part is at least the area of the square times $(1-\sum_{i=1}^4u_i/4)_+$, by Jensen's inequality. The domain $[-1,1]^2$ contains the sublevel set since $E_e\ge x^2+y^4$.

\subt{Extension to nearby budgets}
When $t\ge1$, the optimized sublevel volume in dimension $d=2,4$ lies between $t^{d/4}$ and $t^{d/2}$ times its value at one. Dilation of all variables including $w$ by $t^{1/4}$ proves the inclusion for the lower bound, and contraction by $t^{-1/2}$ proves the other. For $t\le1$ the exponents exchange roles. The reference exponents are $3/4$ and $7/4$. With $a_0=249/250$ and $b_0=2003/2000$ we have
\[
 0.998623^4\max(a_0^{-1},b_0)<1
 <1.001216^4\min(a_0,b_0^{-3}).
\]
This proves the two strict signs everywhere on the rectangle.
\end{proof}
\noindent Once Theorems~\ref{th:main} and~\ref{th:cross} are proved, this calculation locates two crossing budgets on opposite sides of a common interval. In particular
\[
 T_0(e)<0.996<1<1.0015<T_{(z_1^2,z_2^2)}(e)
 \qquad (11/8\le e\le25/18).
\]
\sect{The normalized boundary and its flux}\label{sec:boundary}
\noindent In the planar calculation we suppress $p$ in $e_0$. Write $j=p-1$, $a=p/2$, $\alpha=1/2+1/p$, and use $x=\sqrt t X$, $y=t^{1/p}Y$. Denote the signed power by $f(q)=a\operatorname{sgn}(q)|q|^j$. For $b=em^2$ set
\[
 s=Y+mX,\qquad q+b f(q)=s,\qquad J_b(s)=|q|^p+b f(q)^2 .
\]
The scalar equation has a unique real solution. For $b>0$ the envelope $J_b(s)$ minimizes $|q|^p+(s-q)^2/b$ over $q$. At $b=0$ it is $|s|^p$. The normalized cost, area and reference are
\[
 G=X^2+|Y|^p+J_b(s),\qquad A(m,e)=|\{G\le1\}|,\quad
 \A=|\{X^2+2|Y|^p\le1\}|.
\]
Thus $V=t^\alpha A$ and $U=t^\alpha\A$. For $e>0$ the substitution $q=s+m\sqrt e\,w/\sqrt t$ in the original minimization gives this expression. At any positive level the radial derivative is positive, since
\[
 rG_r=2G+(p-2)(|Y|^p+|q|^p).
\]
Indeed $J_s=2f(q)$, $s=q+b f(q)$, $G_X=2(X+mf(q))$ and $G_Y=2(f(Y)+f(q))$. All positive levels are regular. On the unit level $|X|,|Y|,|q|\le1$.
\subt{Boundary integrals}
Take the four half-edges $(\pm1,z),(\pm z,1)$, $0\le z\le1$, with $(X,Y)=r(x_0,y_0)$ at $G=1$. For a centrally even quantity $B$, define
\[
 \br{B}=\sum_{\rm half\text{-}edges}\int_0^1 \frac{r^2}{D}B\dd z
 =\frac12\int_{G=1}B\,\frac{\dd\ell}{|\nabla G|},
 \qquad D=2+(p-2)(|Y|^p+|q|^p).
\]
Indeed the radial area element is $r\dd r\dd z$ and the opposite half-plane gives the same integral. In particular $0<r\le1$ and $2\le D\le p$. Differentiating $A$ in a parameter $\xi$ gives $A_\xi=-2\br{G_\xi}$. The implicit scalar derivative is regular even at $q=0$. Compactness gives local uniformity, including with respect to $p$.
\subt{Existence at fixed scale}
Write $f=f(q)$. The envelope derivatives give
\[
 G_e=-m^2 f^2,\qquad G_{\logm}=2 f\cdot(q-Y),\qquad A_e=2m^2\br{f^2}>0.
\]
At $e=0$ a shear by $Z=Y+mX/2$ and strict convexity give $|Y|^p+|Y+mX|^p>2|Z|^p$ for $X\ne0$, with a strict loss of area by continuity. As $e\to\infty$, testing $q=0$ gives the limiting cost $X^2+|Y|^p$ and limiting area $2^{1/p}\A$. This proves existence, uniqueness and $C^1$ dependence on $m>0$ by the implicit function theorem.

\subt{Boundary mass and scale derivative}
Set $W_2=\br{f^2}$. The divergence theorem yields $A=\br{XG_X+YG_Y}$. Since $G=1$ implies $b f^2\le1$, and $D\ge p|q|^p$ on the boundary, we obtain
\begin{equation}\label{eq:mass}
 \br{1}\le A/2\le2,\qquad W_2\le p,\qquad m^2W_2\le 2/e\quad(e>0).
\end{equation}
Indeed each of the four contributions to $W_2$ is at most $p/4$ since $2j-p\ge0$. Central symmetry also permits integrating on $q>0$ instead of $Y\ge0$, because the line $q=0$ meets this boundary in only two points.
\par For the next identities put $H=f(Y)$ and $k=f'(q)=aj|q|^{j-1}$. Define the flux and recall the mass
\[
 F=\br{f\cdot(q-Y)},\qquad W_2=\br{f^2}.
 \qquad A_{\logm}=-4F,\qquad
 \dot e_0=\frac{2F}{m^2W_2}\quad\text{at }e=e_0.
\]
The expression for $F$ has severe cancellation at small $m$. A translation in the direction $(1,-m)$ keeps $s$ fixed. For any odd $C^1$ function $\phi(s)$ the vector field $\phi(s)(1,-m)$ has divergence zero. Because $G_X-mG_Y=2(X-mH)$, the divergence theorem gives
\[
 \br{\phi(s)(X-mH)}=0.
\]
The same argument applies to continuous odd $\phi$ by uniform approximation on the compact range of $s$. Put $L=X-em f$, so $q-Y=mL$. Taking $\phi(s)=f(q(s))$ gives $F=m^2\br{f(H-e f)}$.

Taking the field $(\phi(Y),0)$ gives $\br{\phi(Y)(X+mf)}=0$. It follows that
\begin{equation}\label{eq:phi}
 m^2(1+e)\br{f\phi(Y)}=\br{(Y-q)\phi(Y)} .
\end{equation}
In particular, taking $\phi(Y)=Y$ gives the second representation below.
\begin{equation}\label{eq:big}
 I_2=F=\br{f\cdot(q-Y)},\qquad
 I_3=m^2 F=\br{m^2 f q-\frac{Y(Y-q)}{1+e}} .
\end{equation}

\subt{Removing two more small factors for \(p\ge3\)}
This identity is used throughout the range $p\ge3$.
For $e=1+c m^2$ put
\begin{align*}
 R(q,Y)&=aj(j-1)\int_0^1 (1-v)\operatorname{sgn}(z_v)|z_v|^{j-2}\dd v,
 & z_v&=(1-v)q+vY .
\end{align*}
At $p=3$ use the sign for a nonzero argument. At a zero argument its value does not affect the integral unless $q=Y=0$. In that case set $R=aj(j-1)/2$ for the nonnegative corner bound. Both the Taylor increment and the weighted contribution then vanish. The derivative $f'$ is locally absolutely continuous, so Taylor's formula gives $H=f-m kL+m^2 R L^2$. With $\Delta=H-e f$ and $L=X-mH+m\Delta$ this becomes
\[
 (1+m^2 k)\Delta=-mk(X-mH)+m^2(RL^2-c f).
\]
Multiply by $f/(1+m^2 k)$ and integrate. The first term disappears since $fk/(1+m^2k)$ depends only on $s$ and is odd. Thus
\begin{equation}\label{eq:small}
 \boxed{\quad F=m^4 I_1,\qquad I_1=\br{\frac f{1+m^2 k}\,(R L^2-c f)}.\quad}
\end{equation}
The integrand is bounded for bounded parameters including $m=0$ and $p=3$. The possible discontinuity of $R$ at $(q,Y)=(0,0)$ is suppressed by $f$. This removes the need for a separate high-order series at each degree.

For $2<p<3$ the second derivative at the origin is singular. Appendix~\ref{app:low} keeps the product $fR$ together and divides out the additional small factor $p-2$.
\sect{Proof of the planar theorem}\label{sec:planar}
\noindent The normalized cost tends locally uniformly to $X^2+2|Y|^p$ as $m\downarrow0$ for bounded $e$. At the other endpoint, for fixed $e>0$, the minimized term can be written as
\[
 \min_q\big\{|q|^p+(X+(Y-q)/m)^2/e\big\}.
\]
The trial $q=0$ bounds minimizing residuals on compact sets, so this expression converges locally uniformly to $X^2/e$. All unit sublevel sets lie in $[-1,1]^2$ and the limiting boundaries have area zero. Thus
\begin{equation}\label{eq:limits}
 \lim_{m\downarrow0} A(m,e)=\A,\qquad
 \lim_{m\to\infty}\frac{A(m,e)}{\A}=\frac{2^{1/p}}{\sqrt{1+1/e}} .
\end{equation}
In particular the second limit equals one at $e=\E$. For any fixed couplings straddling $\E$ the limiting inequalities are strict. This brackets $e_0$ and proves its limit at infinity.

\partsec{Two bounded ranges of powers}
For $2<p\le32$ we will use a moving upper bound $\bar e(m)$, referred to as the wall. Write $h=p-2$ and let $M$ be the transition scale. The following table specifies two choices, either of which works at a shared endpoint.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Range & $\bar e-1$ & $M$\\ \midrule
$2<p\le3$ & $h(19-2h)m^2/(32+20m^2)$ & $2$\\
$3\le p\le32$ & $9(p^2-2)m^2/[128(1+pm/8)]$ &
$2,\ 5/4,\ 3/4$ on $[3,5], [5,10], [10,32]$\\
\bottomrule
\end{tabular}
\end{center}
\begin{lemma}[Bounded powers]\label{lem:bounded}
For either choice, put $\mathcal R=2F/(m^2 W_2)$. The following inequalities hold.
\begin{align*}
 \text{Band}\quad &\mathcal R>\rho_p B(m) &&(0<m\le M,\ 1\le e\le\bar e),\\
 \text{Wall}\quad &F-\tfrac12 m^2W_2\dot{\bar e}<0 &&(0<m\le M,\ e=\bar e),\\
 \text{Free range}\quad &\mathcal R>\rho_p B(m) &&(m\ge M,\ 1\le e\le\E).
\end{align*}
\end{lemma}
\noindent Appendices~\ref{app:middle} and~\ref{app:low} prove these estimates. Along $e=1$, the first and third imply $A_{\log m}<0$, so $A(m,1)<\A$ by \eqref{eq:limits}. Along the wall,
\[
 \frac{\dd}{\dd\log m} A(m,\bar e(m))
 =-4\big(F-\tfrac12 m^2W_2\dot{\bar e}\big)>0 .
\]
The same initial limit places the wall above the matching coupling. Consequently $1<e_0<\bar e$ through $M$, which gives $e_0\to1$ at zero. For $m\ge M$, the free estimate makes $A(m,\E)$ strictly decreasing to $\A$. Thus $1<e_0<\E$ on that range. The two slope bounds now apply at the root on their respective domains.
\partsec{Unbounded powers}
For $p\ge32$, set $n=pm$, $W=W_2$, $\Phi=2F/m$ and $\mathcal P=e\Phi$. Use
\[
 C=9/128,\qquad g=1+n/8,\qquad
 \bar e=1+C n^2/g,\qquad d=C(1+n/16)/g^2,\qquad \dot{\bar e}=2n^2d .
\]
\begin{lemma}[Unbounded powers]\label{lem:high}
The following three estimates hold.
\begin{enumerate}\setlength{\itemsep}{2pt}
\item For $0<n\le20$ and $1\le e\le\bar e$, $\Phi/n^3>2^{-22}$. At $e=\bar e$, $(\Phi-mW\dot{\bar e})/n^3<0$.
\item For $n\ge20$, $A(m,4n)>\A$. For $n\ge20$, $m\le8$ and $1\le e\le4n$, $\mathcal P>1/512$.
\item For $m\ge8$ and $1\le e\le p$, $(1+e)m^2F>m^{1-1/j}/16$.
\end{enumerate}
\end{lemma}
\noindent Appendix~\ref{app:high} proves the lemma. As before, $A(m,1)$ decreases strictly from $\A$. Along the first wall its logarithmic derivative is $-2m(\Phi-mW\dot{\bar e})>0$, so $1<e_0<\bar e$ there and $e_0\to1$ at zero. In the second range $e_0<4n$. In the third $\E<p$ because $2\log2>1$. The sign of the flux at $\E$ together with \eqref{eq:limits} gives $e_0<\E$ for $m\ge8$.

The boundary mass satisfies $W\le p$ and $m^2W\le2/e$ by \eqref{eq:mass}. At the root the three ranges respectively give
\begin{align*}
 \dot e_0 &=\Phi/(mW)\ge\Phi/n>2^{-22}n^2\ge m^2/4096,\\
 \dot e_0 &\ge m\mathcal P/2>m/1024,\\
 \dot e_0 &\ge eF>m^{-\nu}/32.
\end{align*}
Since $m\ge B(m)$, all imply \eqref{eq:rate}. Together with the two limits, this proves the asserted bijection. The strict signs follow from $A_e>0$ and the order of the threshold. At equality the physical difference has derivative $-t^{\alpha-1}\beta A_e\dot e_0<0$. This completes the deduction of Theorem~\ref{th:main}.

\begin{corollary}[Inverse sensitivity]
For $1<e<\E$ write $m=T_0(e)^\beta$. Then
\[
 0<\partial_e\log T_0(e)<\frac{1}{\beta\rho_p B(m)} .
\]
Also $e_0(m)-1>\rho_p m^2/2$ for $m\le1$, and $\E-e_0(m)>\rho_p m^{-\nu}/\nu$ for $m\ge1$.
\end{corollary}
\noindent These follow by differentiating the inverse and integrating \eqref{eq:rate} from the appropriate end. Uniform conditioning is only claimed on compact subintervals at fixed $p$.

\sect{An analytic bound on the volume response}\label{sec:response}
\noindent We return to physical coordinates. Write $E=E_e$ and $W=t\partial_e V$ in this section. The symbol $W$ here is the response in \eqref{eq:response} for the empty list. We first prove Theorem~\ref{th:all} for this case. Two endpoints of a horizontal section are needed because movement of the left endpoint alone can give a term of the wrong sign.
\partsec{A coordinate adapted to both ends of a section}\label{sec:center}
Put $a=p/2$, $j=p-1$, $s=x+y$. For each $e\ge0$ define $q$ and $g$ by
\[
 q+e g(s)=s,\qquad g(s)=a\,\sg(q)|q|^j,\qquad
 J_e(s)=|q|^p+e g(s)^2.
\]
The left side of the scalar equation is strictly increasing in $q$. Stationarity in $w$ gives $w=-\sqrt e\,g(s)$, $E=x^2+|y|^p+J_e(s)$, $J_e'=2g$, $-\partial_e E=g(s)^2=:F(s)$. On physical rays $rE_r=2E+(p-2)(|y|^p+|q|^p)$. Thus positive levels are compact and regular. In particular $\partial_e V=\int_{E=t} F\dd\ell/|\nabla E|>0$.

\subt{Center and two endpoints}
For fixed $y>0$ let $H_y(s)=(s-y)^2+J_e(s)$, $h(s)=s+g(s)$ and $s_0=h^{-1}(y)$. Then $H_y'=2(h-y)$ and the minimum is $J_{e+1}(y)$, since $q_0=q(s_0)$ solves $q_0+(e+1)a q_0^j=y$. Write
\[
 B(y)=y^p+J_{e+1}(y),\qquad H_y(s_\pm)-H_y(s_0)=r^2,\qquad s_-<s_0<s_+.
\]
Here $r>0$ is the square root of the remaining budget. At either endpoint set
\[
 d=s-s_0,\quad D=h(s)-y,\quad H=h'(s),\quad
 A=|\partial_r s|=r/|D|,\quad M=F(s)A .
\]
Writing $B(y)=tv$, $r=\sqrt{t(1-v)}$, integrating first in $s$ and using central symmetry gives
\begin{equation}\label{eq:fib}
 W=\sqrt t\int_0^1 \frac{t}{B'(y)}
 \frac{M_++M_-}{\sqrt{1-v}}\dd v .
\end{equation}
Indeed each root contributes $F/(2|D|)$ to the level integral and $\dd y=t\dd v/B'(y)$.

\subt{The center Jacobian}
With $\mathcal T=t\partial_t$ at fixed $v$, put $b=B/(yB')$, $z=q_0/y$. Then
\[
 \mathcal T=b y\partial_y+(r/2)\partial_r,\qquad
 b=\frac1p\left(1+\frac{(a-1)(1-z)z^j}{1+z^j}\right),\qquad 1/p\le b\le1/2.
\]
The upper bound also follows from $yB'\ge2B$. Since $yq_0'/q_0\le1$, $yB''\le j B'$, giving
\begin{align*}
 \mathcal T\log(t/B')&=1-BB''/(B')^2\ge1-jb\\
 &\ge \frac1p-\frac{p-2}{2p}\left(1-\frac1p\right)^p
 >\frac1p-\frac3{16}.
\end{align*}
Here $\max_{[0,1]}(1-z)z^j=(1-1/p)^{p-1}/p$ and $\exp(1)>8/3$. The remaining task is to bound the logarithmic loss in the sum of the two endpoint weights.

\partsec{A bound for the two endpoints together}\label{sec:pair}

\noindent Write $g_0=g(s_0)$, $\Lambda=A^2=r^2/D^2$. On $s>0$, $g$ is increasing and convex, and
\[
 g'=\frac{j a q^{j-1}}{1+e j a q^{j-1}},\qquad
 \frac{g'}g=\frac{j}{q+ejg}
\]
is decreasing in the second formula. Implicit differentiation at fixed $r$ gives $\partial_y s=d/D$. Thus, off $s=0$,
\begin{equation}\label{eq:dr}
 r\partial_r\log M=1-H\Lambda+2(g'/g)D\Lambda,\qquad
 \partial_y\log M=\frac dD\left(2\frac{g'}g-\frac{H-D/d}{D}\right).
\end{equation}
Indeed $D\partial_r s=r$ and $D\partial_y s=d$, where the latter identity follows by differentiating the minimum value as well as the endpoint value. On the interval between the center and the endpoint, $D/d$ and $1/\Lambda$ lie between the minimum and maximum of $h'$. For the latter use
\[
 \Lambda=2\int_0^1 \frac{v}{h'(h^{-1}(y+vD))}\dd v,
\]
obtained by substituting $h(u)=y+vD$ into $r^2=2\int_{s_0}^s(h(u)-y)\dd u$.

\subt{When the endpoint is positive}
Write $g=g(s)$ and evaluate $g'$ at $s$. Since $g'$ increases while $g'/g$ decreases on the positive axis, for either endpoint
\[
 \max\{|H-D/d|,|H-1/\Lambda|\}
 \le |g'-g'(s_0)|\le (g'/g)|g-g_0|\le (g'/g)|D|.
\]
The middle inequality follows by comparing $g'(s_0)$ with $g'g_0/g$ in the appropriate order. Also $H-D/d$ has the sign of $D$ by convexity. Hence $0\le(H-D/d)/D\le g'/g$. The $y$ derivative in \eqref{eq:dr} is positive. On the right $H-1/\Lambda\le (g'/g)D$ and $\Lambda\ge1/H$. Since $g'(s)\,(s-s_0)\ge g-g_0$ there, $g'D\ge H(g-g_0)$. Consequently
\[
 r\partial_r M_+\ge A_+g_+(g_+-g_0),\qquad g_\pm=g(s_\pm).
\]
If $s_->0$, then $H_-\Lambda_-\le1$, so $r\partial_r M_-\ge-2r\Lambda_-g_-g'_-$. Also $g'_-(s_+-s_0)\le g_+-g_0$ by convexity, hence $D_+g'_-\le(1+g'_-)(g_+-g_0)$. Using $r=A_+D_+$ yields
\[
 r\partial_r(M_++M_-)\ge A_+(g_+-2g_-)(g_+-g_0)\ge-\tfrac18 M_+ .
\]
For the last inequality, when $g_+-2g_-<0$ replace $g_0$ by $g_-$ and use $(1-2u)(1-u)\ge-1/8$ on $[0,1]$. This costs at most $1/16$ in the logarithmic derivative under $\mathcal T$.

\subt{When the left endpoint is negative}
Set $u=-s_->0$, $L=y+h(u)$ and $N=r^2/2-by(u+s_0)$. Expansion of the energy difference gives
\[
 r^2=u^2+2uy+ys_0+s_0g_0+J_e(u)-J_e(s_0)\ge 2uy+ys_0 .
\]
Indeed $J_e(s_0)=2\int_0^{s_0}g(v)\dd v\le s_0g_0$ by convexity. Since $b\le1/2$, we have $N\ge uy/2$. Implicit differentiation yields $\mathcal T u=N/L$. Substitution into $M_-=r g(u)^2/L$ gives
\[
 \mathcal T\log M_-=\frac12-\frac{by}{L}
 +\frac{N}{L^2}\left(\frac{2g'(u)L}{g(u)}-1-g'(u)\right)\ge0 .
\]
Here $by/L\le1/2$, and the bracket is nonnegative since $u g'(u)\ge g(u)$ and $L\ge u+g(u)$. At $s_-=0$, $M_-$ and its first derivatives vanish. Inserting both cases in \eqref{eq:fib} proves $t\,\partial_t\log W>1/2+1/p-3/16-1/16=1/4+1/p$.

Locally in $t>0$, near $v=0$ the endpoints stay separated from $s_0$, with bounded weights and derivatives, and $t/B'=O(v^{1/p-1})$. Near $v=1$ the positive center is regular. Factoring $(s-s_0)^2$ out of $H_y(s)-H_y(s_0)$ gives smooth inverse branches in signed $r$. These bounds justify differentiation, including when $2<p<3$.

\subt{Control as the budget tends to zero}
Here is the endpoint estimate needed for the subsequent differentiations. Uniformly for $e$ in compact subsets of $(0,\infty)$, $V,U,tV_t,tU_t$ are $O(t^\alpha)$. In fact $W=2t^{1+\alpha}m^2 W_2$ by the normalization. Both $W_2$ and its $m$ derivative are bounded near zero. To see this, use the fixed half-edges, the implicit equation for $q$ with derivative $1+em^2 f'(q)\ge1$ in the notation of Section~\ref{sec:boundary}, and the radial equation with $rG_r\ge2$ at the boundary. These control the differentiated integrand also at $q=0$ since $p>2$. Thus $W,tW_t=O(t^{\alpha+2j/p})$.

\sect{Preserving a single crossing under convolution}\label{sec:transfer}
\noindent We first bound how much the logarithmic slope of one section kernel can decrease. We then use this bound for both the response and the signed difference. The two arguments require different information about the kernel.
\partsec{How far a section density can change}\label{sec:kernel}
In this section the constant $U=32/5$ denotes the upper exponent. The reference volumes carry subscripts. Write $z(s)=P^{-1}(s)$ for the inverse on the positive half-line and set
\[
 K(s)=2z'(s),\qquad c(s)=-sK'(s)/K(s)=P(z)P''(z)/P'(z)^2.
\]
Integration over the added coordinate replaces each volume $V_*$ by $\int_0^t K(s)V_*(t-s)\dd s$. Weight the exponents by $z^r\dd\mu(r)/P(z)$ and denote the mean, variance and third central moment by $l,v,h$. Differentiation in $\log z$ gives $l'=v$ and $v'=h$. Moreover
\[
 K(s)=\frac{2z(s)}{s\,l},\qquad \frac{\dd\log z}{\dd\log s}=\frac1l,\qquad
 c=1-\frac1l+\frac{v}{l^2}.
\]
For $0<s\le d$ this implies
\begin{equation}\label{eq:ratioK}
 z(s)/z(d)\le(s/d)^{1/U},\qquad
 K(s)/K(d)\le (U/2)(s/d)^{1/U-1}.
\end{equation}

\begin{lemma}[Maximum and maximum decrease]\label{lem:drop}
For all $s>0$ and $0<s_1\le s_2$,
\[
 \tfrac12\le c(s)\le \tfrac{1369}{1280},\qquad c(s_1)-c(s_2)\le d_*:=\tfrac{1061}{4320}<\tfrac14.
\]
\end{lemma}
\begin{proof}
The variance satisfies $v\le(U-l)(l-2)$ by averaging $(r-2)(U-r)\ge0$. Hence $c\le (U+1)/l-2U/l^2\le(U+1)^2/(8U)$. The lower bound is immediate.

For a single exponent $c$ is constant. Otherwise $l$ increases strictly with $s$. With $b=l-2$, nonnegativity of the expectation of $(r-2)(r-l-v/b)^2$ gives $h\ge v^2/b-bv$. Consequently
\begin{align*}
 \frac{\dd c}{\dd l}
 &=\frac{1+h/v}{l^2}-\frac{2v}{l^3}
 \ge\frac{3-l}{l^2}+\frac{v(4-l)}{(l-2)l^3}\\
 &\ge\begin{cases}
 (3-l)/l^2,& l\le4,\\
 (4U-(U+1)l)/l^3,& l\ge4.
 \end{cases}
\end{align*}
For $3\le l\le4$ bound $1/l^2$ by its chord. The possible decrease there is at most $\int_0^1 x((1-x)/9+x/16)\dd x=17/432$. On $[4,U]$ the second bound is the derivative of $(U+1)/l-2U/l^2$ and is negative. The combined decrease is at most
\[
 17/432+U/8-3/4+1/U=1061/4320 .
\]
\end{proof}
\noindent For $P(z)=z^2+z^6$, the maximum $c=49/48$ occurs at $l=24/7$, hence at $z^4=5/9$. Thus the pointwise inequality $1-c\ge0$ fails even for this polynomial.

\partsec{A cumulative inequality for repeated convolution}\label{sec:convolution}

\noindent Suppose $W_*(t,e)=t\partial_e V_*(t,e)>0$ and $t\partial_t W_*>\sigma W_*$, with $1/4\le\sigma<1$. Set $A(t)=W_*(t,e)/t^\sigma$. After adding one coordinate,
\[
 \frac{W_{\rm new}(t,e)}{t^\sigma}
   =t\int_0^1 (1-u)^{\sigma-1} K(tu)A(t(1-u))\dd u.
\]
The derivative falling on $A$ has positive sign. To treat the remaining derivative let $w(u)=(1-u)^{\sigma-1}$ and $\eps=89/1280$. For $0<r\le1$,
\begin{align*}
 \int_0^r w(u)(1-c(tu))K(tu)\dd u
 &\ge r K(tr)-\eps\int_0^r(w(u)-1)K(tu)\dd u\\
 &\ge r K(tr)\left(1-\frac{\eps U}{2\sigma}\right)
 \ge \frac{11}{100}rK(tr).
\end{align*}
Indeed $(uK(tu))'=(1-c(tu))K(tu)$ and $uK(tu)\to0$ at zero. Use \eqref{eq:ratioK}, $u=rx$ and $w(rx)-1\le x(1-x)^{\sigma-1}$. Denote the integral on the left by $D_t(r)$ and let $a_t(u)=A(t(1-u))$. The function $a_t$ is positive and decreasing. On $0<l<h<1$,
\[
 \int_l^h a_t(u)D_t'(u)\dd u
 =a_t(h)D_t(h)-a_t(l)D_t(l)+\int_l^h (-a_t'(u))D_t(u)\dd u .
\]
The first term is nonnegative, and the second vanishes as $l\downarrow0$. The endpoint bounds below allow $h\uparrow1$. This gives a nonnegative contribution, while the derivative falling on $A$ is strictly positive. Take $\sigma=1/4+1/p$ and iterate to finish Theorem~\ref{th:all}.

\subt{Single crossing from the planar input}
Keep $\sigma=1/4+1/p$. Start with Theorem~\ref{th:main}, and assume inductively that the crossing statement holds for the current volumes $V_*,U_*$. For $1<e<\E$ let $f(t)=V_*(t,e)-U_*(t)$, $b=T_*(e)$ and $e_*(t)$ be the crossing coupling. For $t>b$,
\[
 H(t)=t[-f(t)]=\int_e^{e_*(t)}W_*(t,\xi)\dd\xi,\qquad t H'(t)>\sigma H(t).
\]
The derivative at the moving upper end contributes positively. The convolved difference is positive up to and including $b$, since only smaller budgets enter the integral. For $t>b$ the new difference is $P_+-N$, where
\[
 P_+=\int_0^b K(t-u) f(u)\dd u,\qquad
 N=\int_{b/t}^1 K(t(1-v))H(tv)\,\frac{\dd v}{v}.
\]
Put $C_t=\min_{[t-b,t]} c$. Then $tP_+'\le-C_tP_+$, since $t/(t-u)\ge1$ and $c\ge0$. For $b/t\le v<1$, $0<t(1-v)\le t-b$. Comparing to a minimizer on $[t-b,t]$ in Lemma~\ref{lem:drop} gives $c(t(1-v))\le C_t+d_*$. Its moving-end term is zero because $H(b)=0$. Differentiating under the integral gives $tN'>(\sigma-C_t-d_*)N$, where the prime denotes the derivative in $t$. Thus
\[
 t\frac{\dd}{\dd t}\log(N/P_+)>\sigma-d_*=\frac{19}{4320}+\frac1p.
\]
As $t\downarrow b$, $P_+$ tends to a strictly positive finite number and $N$ tends to zero by local integrability of the kernel and continuity of the difference. Integrating the displayed inequality from any fixed $t_0>b$ forces the ratio to diverge at infinity. Write $T>b$ for its unique passage through one. For the new volume difference $\Delta=P_+-N$ we obtain the quantitative transversality estimate
\begin{equation}\label{eq:transverse}
 -T\Delta'(T)=P_+(T)\left[t\,\frac{\dd}{\dd t}\log(N/P_+)\right]_{t=T}
 >\left(\frac{19}{4320}+\frac1p\right)P_+(T)>0 .
\end{equation}
The positive mass $P_+(T)$ depends on the previous crossing and on the added cost. The inherited signs at $e=1,\E$ and $\partial_e V_{\rm new}>0$ give a unique coupling threshold for each $t$. In fact the derivative of the new threshold satisfies
\[
 T e_{\rm new}^\prime(T)=\frac{-T\Delta^\prime(T)}{\partial_e V_{\rm new}(T,e)}
 >\left(\frac{19}{4320}+\frac1p\right)
 \frac{P_+(T)}{\partial_e V_{\rm new}(T,e)} .
\]
This lower bound depends on the convolution, unlike the explicit planar bound in \eqref{eq:rate}. At the old coupling threshold every smaller budget contributes positively to the new difference. Hence the new coupling threshold is strictly smaller. The unique budget for every interior coupling gives surjectivity. This proves the induction step and Theorem~\ref{th:cross}.

\subt{Endpoint justification}
The bounds at the end of Section~\ref{sec:response} propagate under each convolution. Scaling the integration variable by $t$ gains a factor $O(t^{1/U})$ by \eqref{eq:ratioK}, including after logarithmic differentiation because $|sK'(s)|\le(1+\eps)K(s)$. After $k$ additions $W_*$ and $t\,\partial_t W_*$ are $O(t^{\alpha+2j/p+k/U})$ near zero. Thus the response integral and its differentiated form are locally dominated, up to constants, by $u^{1/U-1}(1-u)^{\alpha+2j/p+k/U-1}$. For $N$ on a compact interval of $t>b$, $v$ stays away from zero and $H,H'$ are bounded up to $b$ from the right. The singularity at $v=1$ is controlled by $(1-v)^{1/U-1}$. For $P_+$ the kernel arguments stay positive there. For the integration by parts one may first truncate at both ends, then take limits. The primitive vanishes at zero and $W_*(t,e)/t^\sigma$ vanishes as $t\downarrow0$ for the value of $\sigma$ used in the induction.

\begin{corollary}[Pure powers]
In the same list one may also include separate terms $a|z|^r$ for arbitrary $a>0$ and finite real $r\ge1$.
\end{corollary}
\begin{proof}
Here $K(s)=2s^{1/r-1}/(ra^{1/r})$ and $c=1-1/r$ is constant. The response calculation has $1-c=1/r>0$ pointwise, and the comparison for $N/P_+$ has zero drop in $c$. The endpoint estimates now gain $O(t^{1/r})$, so in the accumulated exponent each such coordinate contributes $1/r$ in place of $1/U$. Thus either kind of coordinate may be appended at any induction step. This argument gives no extension of the allowed mixing interval within a single nonhomogeneous cost.
\end{proof}
\sect{Reproducibility and limits}\label{sec:repro}
\begingroup\small
\noindent The companion archive \texttt{EULER-P4-v1.0.0-SUPPLEMENT.zip} contains the programs, inputs and results.\par
\noindent Zenodo DOI \href{https://doi.org/10.5281/zenodo.25293572}{\texttt{10.5281/zenodo.25293572}}. The SHA-256 digest of the archive is\par
\noindent{\ttfamily 811c66097472e4cc85834ff24bc619936b305d2a0d9c5b35c6627d5a506d2e7b}\par
\smallskip
\noindent On x86-64 Linux, verify \texttt{SHA256SUMS}. Run from the archive root with assertions enabled.
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Command & Expected output file for comparison\\ \midrule
\texttt{python3 -B replay.py -{}-jobs 4}&\texttt{REPLAY.json}\\
\texttt{python3 -B verification/integer/run.py -{}-jobs 4}&\texttt{SECOND.json}\\
\texttt{python3 -B verification/slices.py}&\texttt{verification/slices.json}\\
\texttt{python3 -B verification/abel.py}&\texttt{verification/abel.json}\\
\bottomrule
\end{tabular}
\end{center}
\noindent We used CPython 3.12.16 and GCC 14.2.0 with C++20 and the undefined-behavior sanitizer for arithmetic diagnostics. No earlier archives are required.
\subt{Finite tests}
\noindent Midpoint splits reconstruct the covers. Each leaf bounds an integral over a continuum of parameters.
\begin{center}
\begin{tabular}{@{}lrrrl@{}}
\toprule
Module & Initial boxes & Leaves & Boundary intervals & Arithmetic\\ \midrule
E63 &3,521&92,194&78,820,416& Outward binary64\\
E64 &408&10,401&10,461,696& Outward binary64\\
E65 &54&1,001&375,168& Directed integers\\ \midrule
Total &3,983&103,596&89,657,280&\\
\bottomrule
\end{tabular}
\end{center}
\noindent We check $20$ high-power outer estimates separately. Rational arithmetic checks signs, rates, counts and box volumes from raw sums. The second driver uses directed dyadics for the bounded range and higher precision for large powers. Appendix~\ref{app:second} details the shared components.

The first driver checks Proposition~\ref{prop:quartic} (alone with \texttt{-{}-example-only}) and runs \texttt{E62/fibers.py}. The last two verify Proposition~\ref{prop:slice} and the constants and polynomial identities of Appendix~\ref{app:abel}, respectively. Sections~\ref{sec:response} and~\ref{sec:transfer} and Appendix~\ref{app:abel} need no numerical certificate.

\subt{Assumptions and open questions}
Appendices~\ref{app:middle} and~\ref{app:low} specify the floating-point assumptions. Trial values can depend on the compiler or math library. Investigate any mismatch. Matching hashes cannot validate the analysis. An analytic proof of the planar sign, the optimal slope constant and the maximal class of admissible mixtures remain open here. We make no claim of monotonicity in $p$ or of transfer for cross terms between added coordinates.

\subt{Provenance and verification status}
Atsuo Sadahiro initiated and directed the research. OpenAI ChatGPT was used extensively for derivations, software development, computations, checks and writing. Most of the text was AI-generated. The author understands the main conclusions and parts of the proofs and has not reviewed the verification code. External review, formal verification and priority remain open.

\smallskip
\noindent The author received no funding and declares no competing interests. The article and data are licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}. The verification code is licensed under the MIT License.\par
\endgroup

\clearpage
\appendix
\sect{The bounded range from three to thirty-two}\label{app:middle}
\noindent We prove Lemma~\ref{lem:bounded} on $3\le p\le32$. We follow the boundary notation of Section~\ref{sec:boundary} and the three forms $I_1,I_2,I_3$ in \eqref{eq:small} and \eqref{eq:big}. The computation uses outward interval arithmetic in the sense of \cite{MKC}. Each box controls an integral over complete boundary segments, even when the parameter intervals touch an endpoint of a scale range.
\par The wall $\bar e$ obeys $\dot{\bar e}=2m^2d$ with the following constants.
\[
 C=\frac{9(p^2-2)}{128},\quad K=\frac p8,\quad
 \bar e=1+\frac{C m^2}{1+Km},\qquad
 d=C\,\frac{1+Km/2}{(1+Km)^2}.
\]

We use $T=2^{30}$ and $\lambda=1/4096$. On the wall it suffices to prove $F-dm^4W_2<0$.
\partsec{The tail beyond the finite calculation}\label{sec:tail}

\noindent Let $\delta=1/m\le 2^{-30}$ and $1\le e\le \E$. Then $e<3p/4$ since $\log 2>2/3$. Write $Z=e m f=X+\delta(Y-q)$ and $Q=m^{1/j}q$, so $|Q|=(|Z|/(ae))^{1/j}$. By \eqref{eq:big},
\[
 U_3=(1+e)m^{-(1-1/j)}I_3=
 \br{(1+1/e)|Z||Q|-\delta^{1-1/j}Y(Y-q)}.
\]
The possible negative term is at most $2\sqrt\delta\le 2^{-14}$ in magnitude. On the two $|x_0|=1$ half-edges, $r>1/2$ by testing $q=0$ at $r=1/2$, where $G\le1/4+1/8+(1+\delta)^2/4<1$. Hence $|Z|>3/8$, so $|Q|\ge p^{-2/j}\ge1/4$ by $2^{p-1}\ge p$. On these edges $r^2/D\ge1/128$, while it is at most $1/2$ everywhere. Therefore
\[
 U_3\ge2\left(\frac{3/32-2^{-14}}{128}-2^{-15}\right)>2^{-10}.
\]
Since $(1+e)m^2W_2\le4(1+2\delta)^2<8$, the quantity $m^\nu 2F/(m^2 W_2)=2U_3/[(1+e)m^2W_2]$ exceeds $2^{-12}$.
\partsec{Enclosing each boundary segment}

\noindent A parameter box and a half-edge segment specify intervals for $p,m,e,x_0,y_0$. Use subscripts $-$ and $+$ for lower and upper endpoints and put $\sigma=|y_0+m x_0|$. For the band use $e=1+v(\bar e-1)$ with $v\in[0,1]$. The coefficient $C/(1+Km)$ and $d$ increase with $p$ and decrease with $m$ by differentiation. Indeed $C$ has logarithmic slope in $p$ above $2$ and the squared denominator costs less than $2$. The wall is increasing in both $p$ and $m$.
\subt{Upper radius from a supporting line}
Write $R$ for the unknown level radius in this construction. Let $\rho>0$ and $0\le t_0\le1$ be arbitrary proposals. Put $z\in[0,1]$ close to $\rho(y_0)_-$, $d_0=p_+ t_0^{p_+-1}$, and $u=(x_0^2)_-$. At the true level $|q|,Y\le1$, so powers can be reduced by replacing $p$ by $p_+$. Support $X^2$ at radius $\rho$, $Y^{p_+}$ at $z$ and $|q|^{p_+}$ at $t_0$ in absolute coordinates. Minimizing the affine support plus the residual quadratic costs at most $b_+d_0^2/4$ in the lower estimate. This gives
\[
 R\{2\rho u+p_+z^{p_+-1}(y_0)_-+d_0\sigma_-\}
 \le1+\rho^2u+(p_+-1)(z^{p_+}+t_0^{p_+})+b_+d_0^2/4 .
\]
Take the smaller of one and the quotient if the denominator is positive.
\subt{Lower radius from a feasible point}
The minimized term increases with $|s|$ and decreases with $b$. At $\rho$ use $\sigma_+,b_-$ and bound the quadratic and power costs by $Q_+,P_+$. The first trial is $q=\rho\sigma_+-b_-d_0/2$, giving penalty $b_-d_0^2/4$ even when $b_-=0$. A second possible trial at $b_->0$ is $q=t_0$. Include $\rho^2(x_0^2)_+$ and the bound on $(\rho y_0)^p$ in the corresponding sums. Scaling the trial by $\tau\in[0,1]$ gives the sufficient test
\[
 \tau^2\left(Q_++\frac{P_+}{1+(p_--2)(1-\tau)}\right)\le1
 \quad\Longrightarrow\quad R\ge\tau\rho .
\]
Indeed $\tau^{p_--2}\le[1+(p_--2)(1-\tau)]^{-1}$ by convexity of the negative power. The fallback for $Q_++P_+>1$ uses $\tau=(Q_++P_+)^{-1/2}$.
\subt{Residual}
Bound $|q|$ in $[0,1]$ by inverting $z+abz^j=R\sigma$. At a lower trial use upper $ab$, lower $j$, and lower right side. At an upper trial reverse these choices. The scalar map increases strictly, so tested inequalities enclose every root. Recover signs from $s$ and intersect $f$ with $(s-q)/b$ when $b_->0$.

\partsec{Continuous power and flux enclosures}

\noindent The original solver assumes binary64 basic arithmetic, round to nearest with gradual underflow, correctly rounded square root and decimal parsing, and no reassociation or contraction. Execution uses a 64-bit Linux build with GCC. In each bounding operation \texttt{up} and \texttt{dn} move one representable value outward by the binary64 bit order, handling zero explicitly. Multiplication uses all four corners. Division requires a strictly positive lower denominator. Only bounded, finite outputs are admitted. The generated dyadic edge coordinates and degree offsets are exact. Ordinary floating powers are used for proposals. Every accepted bound follows from the interval operations, the clipped endpoints or the supporting and feasibility tests above.
\subt{Enclosing real degrees}
The power routine takes a nonnegative base and a dyadic exponent with denominator dividing $1024$. It uses integer squaring for the whole part and successive outward square roots for the bits of the fractional part. For $0\le x\le1$, $x^\beta$ increases in $x$ and decreases in $\beta$. Above one it increases in both variables. This encloses whole exponent intervals using only their endpoints. Negative arguments use the signed or absolute power required in the formula. The unsigned zero power in a remainder bound is one.
\subt{Taylor term}
On the chosen half-edges $Y\ge0$. For $q,Y\ge0$ the integral $R/(aj(j-1))$ in \eqref{eq:small} increases in both endpoints and decreases in $j$. For nonnegative $u,v$ its corner value is
\[
 \frac{v^j-u^j-j u^{j-1}(v-u)}{j(j-1)(v-u)^2}.
\]
Intersect with the interval between $\min(u,v)^{j-2}/2$ and $\max(u,v)^{j-2}/2$. Use the latter alone for very close endpoints. If the $q$ interval extends below zero, the signed integrand is bounded using the largest positive and negative magnitudes separately. In the additional small-form band with $m\ge1/2$, monotonicity in both endpoints also allows the opposite-sign corner $q=-u<0,Y=v\ge0$ to be evaluated as
\[
 \frac{v^j-(j-1)u^j-j u^{j-1}v}{j(j-1)(u+v)^2}.
\]
Enclose $j$ in this expression by interval arithmetic. Near $u+v=0$ the universal interval $[-1/2,1/2]$ suffices.
\subt{Integral and scale}
Use $r^2/D$ for each enclosed integrand. The quotient $|f|/(1+m^2 k)$ may be tightened using $|f||q|/(|q|+m^2j|f|)$, increasing in each of $|f|,|q|$. The wall tests use, respectively,
\[
 I_1-dW_2,\qquad I_2-dm^4W_2,\qquad I_3-dm^6W_2.
\]
Each must be used with its own scale. One strictly negative upper endpoint suffices. The band and free conditions use any one positive lower bound meeting the rate requirement.

\partsec{A verifiable finite cover}

\noindent Split $[3,4]$ into quarters and $[4,32]$ into unit intervals. In each resulting slab with right endpoint $h$, the free test extends to $H=3h/4-3/8$. Indeed $\log 2>2/3$ follows by integrating $2/(1-x^2)$ from $0$ to $1/3$. Hence
\[
 \E<\frac1{4/(3p)+8/(9p^2)}
 =\frac{3p}4-\frac{3p}{2(3p+2)}\le\frac{3p}4-\frac38\le H .
\]
The initial boxes split at the following internal cuts, dropping entries outside the stated domain or equal to an endpoint.
\begin{itemize}\setlength{\itemsep}{1pt}
\item Band and wall, $m\in[0,M]$. Use $1/16,1/8,3/16,1/4,3/8,1/2,3/4,1,5/4,3/2$. Split the band fraction $v\in[0,1]$ in half. The wall fixes $v=1$.
\item Free, $m\in[M,T]$. Use $1,5/4,3/2$, powers of two from $2$ through $2^{10}$, then powers of four from $4^6$ through $4^{15}=T$. Split $[1,H]$ at $2,4,8,16$ as applicable.
\end{itemize}
The loader builds 3,521 initial boxes. Integer midpoint cuts must recover the precise leaves of the proposed subdivision. The deepest subdivision uses 14 cuts. Each leaf uses $n$ equal closed subintervals per half-edge. The raw interval sums exclude the common factor $1/n$.
\subt{Rate test in rational arithmetic}
For each box take the largest of the lower bounds
\[
 R_{\rm low}=\max\left\{\frac{2I_{1,-}}{W_{2,+}},\
  \frac{2I_{2,-}}{m_+^4 W_{2,+}},\
  \frac{2I_{3,-}}{m_+^6 W_{2,+}}\right\},
\]
retaining positive numerators only. Inactive tests are zero. For $m_+\le1$ require $R_{\rm low}>\lambda$. For $m_-\ge1$ require $R_{\rm low}\,m_-^3\,2^k>\lambda$ where $k\ge0$ is the largest integer with $2^{\lceil k(p_+-1)\rceil}\le m_-$. This works because $2^k\le m^{1/(p-1)}$. No box crosses one in its interior.
\begin{center}\small
\begin{tabular}{lrrr}
\toprule
Test & Boxes & Boundary segments & Strict lower bound\\\midrule
Band &51,252&42,849,024&0.00024712\\
Free &11,110&8,350,016&0.00024446\\
Wall &29,832&27,621,376&0.0000001089\\\midrule
Total &92,194&78,820,416&\\\bottomrule
\end{tabular}
\end{center}
The first two bounds are normalized rates, both above $1/4096$. The wall column bounds the negative of the chosen upper endpoint after division by $n$ in its own scale. It certifies sign only. Of all leaves, 4,629 are within $[14,16]$. The calculation covers each real degree between the endpoints.

This ends the proof of Lemma~\ref{lem:bounded} for $3\le p\le32$.

\sect{The range near the quadratic endpoint}\label{app:low}
\noindent We now prove Lemma~\ref{lem:bounded} for $2<p\le3$. Throughout this appendix $h=p-2$, $W=W_2$ and $H=f(Y)$. Here $k$ denotes $f(q)/q$ extended continuously, so $f'(q)=jk$. This convention separates the power $|q|^h$ from the constant $j$.
\partsec{Two cancellations uniform in the degree}

\noindent Set $0<h\le1$, $j=1+h$, $H=f(Y)$, $k=a|q|^h$, $f=kq$, $z=(e-1)/h$. Put
\[
 F=\br{f\cdot(q-Y)},\qquad W=\br{f^2},\qquad
 A_{\logm}=-4F,\qquad \dot e_0=\frac{2F}{m^2W}\quad\text{at the root}.
\]
For every continuous odd function $\phi$ the two divergence-free fields $\phi(s)(1,-m)$ and $(\phi(Y),0)$ give
\[
 \br{\phi(s)(X-mH)}=0,\qquad
 \br{\phi(Y)(X+mf)}=0.
\]
Use the divergence theorem for smooth fields and then uniform approximation. Since $q-Y=mX-em^2f$, the identities imply
\[
 F=m^2\br{f(H-e f)},\qquad m^2(1+e)\br{f\phi(Y)}=\br{(Y-q)\phi(Y)}.
\]
\subt{At small scales}
Let $L=X-em f$, $b_0=z/m^2$, $\Psi_h(u)=(u^h-1)/h$, $\Psi_0(u)=\log u$ for $u>0$. Extend $u\Psi_h(u)$ by zero at zero. Define
\[
 D_h(v)=\frac{v\Psi_h(|v|)-(v-1)}{(v-1)^2},
 \qquad D_h(1)=j/2,\qquad D_h(0)=1.
\]
Write $H=f-mjkL+m^2R L^2$ by the divided Taylor remainder of $f$ at $q$. Direct substitution gives $fR=h k^2D_h(Y/q)$ for $q\ne0$. At $q=0$ assign zero to the product, interpreting the Taylor identity after multiplication by $f$. No bound on $f''(0)$ is required. With $\Delta=H-e f$ we have $L=X-mH+m\Delta$, hence
\[
 (1+jm^2 k)\Delta=-mjk(X-mH)+m^2(RL^2-hb_0 f).
\]
Multiply by $f/(1+jm^2 k)$ and integrate. The first term vanishes by the $s$ identity since $fk/(1+jm^2 k)$ is odd in $s$. Thus
\[
 \boxed{\displaystyle I=\frac{F}{hm^4}
 =\br{\frac{k^2}{1+jm^2 k}\left(D_h(Y/q)L^2-b_0 q^2\right)}.}
\]
\subt{At intermediate and large scales}
Put $\lambda=a2^{-h}$ and $P=mf$. In $(1+\lambda m^2)F$, combine the $H-e f$ identity with the original flux. The two terms are $m^2\br{f(H-\lambda Y)}$ and $m^2\br{f(\lambda q-e f)}$. Use $H-\lambda Y=h\lambda Y\Psi_h(2|Y|)$, the $Y$ identity above, and $\lambda q/f=(2|q|)^{-h}$ off $q=0$. On the chosen half-edges this gives
\[
 \boxed{\displaystyle J=\frac{(1+\lambda m^2)F}{h}
 =\br{\frac{\lambda Y\Psi_h(2Y)(Y-q)}{1+e}
 +P^2\left[\Psi_h\left(\frac1{2|q|}\right)-z\right]}.}
\]
The term with $P^2$ is zero at $q=0$ by continuity. Both formulas remove the factor $h$ before integration.

\partsec{Trapping the threshold}

\noindent Define the moving upper bound and its derivative by
\[
 C=(19-2h)/32,\qquad g=1+5m^2/8,\qquad
 \bar e=1+hC m^2/g,\qquad d=C/g^2,\qquad \dot{\bar e}=2hm^2d.
\]
Write $B=\min(m^2,m^{-\nu})$, $T=2^{36}$. For the first two rows below use $e=1+v(\bar e-1)$, so $b_0=vC/g$. For the last row use $e=1+hz$. The tail argument and the finite tests below give the required bounds.
\begin{center}\small
\begin{tabular}{llll}
\toprule
Test & Scale & Parameter & Strict inequality\\ \midrule
Band & $0<m\le2$ & $0\le v\le1$ & $2F/(m^2W)>h B/4096$\\
Wall & $0<m\le2$ & $v=1$ & $I-dW<0$\\
Free & $2\le m<\infty$ & $0\le z\le3/4$ & $2F/(m^2W)>h B/4096$\\
\bottomrule
\end{tabular}
\end{center}
The free range covers $1\le e\le\E$. Indeed let $u=2+3h/4$, $v_1=1+3h/4$ and $R(h)=(2+h)\log(u/v_1)$. Then $R''=3/(8u^2v_1^2)>0$, $R(0)=\log4$ and $R(1)=3\log(11/7)$. Since $(11/7)^3<4$, convexity gives $R(h)<\log4$ for $0<h\le1$, or $\E<1+3h/4$.
\partsec{An analytic estimate for the whole tail}

\noindent Take $m\ge T$, $0<h\le1$ and $0\le z\le3/4$. Write $Q=\br{P^2}=m^2W$. From the inverse equation,
\[
 eP=X+(Y-q)/m,\qquad |P|\le2,\qquad
 |q|=(|P|/(am))^{1/j}\le\sqrt{2/m}\le1/128.
\]
On the two half-edges with $|x_0|=1$, the radius exceeds $1/2$. Testing $q=0$ at this radius gives the upper cost $1/4+1/4+(1+1/m)^2/4<1$. Hence
\[
 |P|\ge(1/2-2/m)/(7/4)>11/40,\quad r^2/D>1/12,
 \quad Q>2(11/40)^2/12>1/80.
\]
\subt{The potentially negative part}
The first term of $J$ is nonnegative when $Y\ge1/2$. Below $1/2$ use $\Psi_h(u)\ge\log u$ and $\log x\le x-1$. Its negative part is bounded above by
\[
 \frac34(Y^2+Y/128)\log(1/(2Y))
 \le\frac34\left(\frac1{16}+\frac1{256}\right).
\]
Indeed $Y^2\log(1/(2Y))\le Y/2-Y^2$ and $Y\log(1/(2Y))\le1/2$. The total weight of the four edges is at most two, so the loss is less than $1/10$.
\subt{The gain uniform as the degree drops to two}
Where $q\ne0$ let $x=1/(2|q|)$. Then $x^j=am/(2^j|P|)\ge m/8$, whence
\[
 \Psi_h(x)\ge\log x\ge33(\log2)/2>11,\qquad
 \Psi_h(x)\ge x^h/2\ge m^{h/j}/6 .
\]
For the first inequality use $\log2>2/3$, obtained by integrating $2/(1-v^2)$ up to $1/3$. For the second use $(1-x^{-h})/h\ge1-1/x\ge1/2$ and $8^{h/j}\le\sqrt8<3$.
 
Now $(9/10)\Psi_h(x)-z>8$. This part contributes more than $8Q>1/10$. Using the remaining tenth gives
\[
 J>m^{h/j}Q/60,\qquad
 \frac{2F}{hm^2W}=\frac{2J}{(1+\lambda m^2)Q}>
 \frac{m^{h/j-2}}{75}=\frac{m^{-\nu}}{75}.
\]
Here $1+\lambda m^2\le(5/2)m^2$. This proves the free test beyond the finite calculation, without requiring a positive lower cutoff on $h$.

\partsec{Segment enclosures}
Use the supporting, feasible and residual bounds of Appendix~\ref{app:middle}. In computing the parameters, $C$ decreases in $h$, $hC$ increases and $m^2/g$ increases in $m$. Use these monotonicities for $z$ and $e$. All enclosures touching $h=0$ or $m=0$ concern the positive part of that cell.
\subt{Further intersections}
Since $f=ks/(1+bk)$ and the multiplying ratio increases in $k$, intersect the enclosure of $f$ with this formula. Also use $|q|^p=fq/a$ and
\[
 L=r\frac{x_0-em k y_0}{1+bk}=\frac{q-Y}{m},\qquad
 P=\frac{X+(Y-q)/m}{e},\qquad
 \frac{Y}{|q|}=\frac{y_0(1+bk)}{\sigma}.
\]
Use only quotients separated from zero in their denominators. Monotonicity in $k$ encloses $k^2/(1+jm^2k)$ by the corresponding endpoint values.

\partsec{Bounding the two divided expressions}

\noindent On positive arguments $\Psi_h(t)$ increases in $t$ and $h$. The latter follows by writing $\Psi_h(t)=\int_0^{\log t}\exp(hs)\dd s$. For $t\ge0$, $D_h(t)$ increases weakly in $h$ and decreases weakly in $t$, since for $t>0$
\[
 D_h(t)=j\int_0^1(1-u)(1+u(t-1))^{h-1}\dd u .
\]
Use the explicit quotient for monotonicity in $h$. Thus $0\le D_h(t)\le1$. Near one, enclose it by $j/2$ times the interval with endpoints $1$ and $1/t$. At $t=-v\le0$,
\[
 D_h(-v)=\frac1{1+v}-\frac{v\Psi_h(v)}{(1+v)^2}\in[-1,3/2].
\]
For $v\ge1$, $\Psi_h(v)\le v-1$. Below one, $|v\Psi_h(v)|\le -v\log v\le \min(1/2,\sqrt v)$, by maximizing the elementary functions. Use the full interval $[-1,3/2]$ if $q$ can cross zero. Zero bases with zero lower exponent use one for the upper bound and, where the exponent may be positive, zero for the lower bound.
\subt{A one-sided replacement}
In $J$ replace $\Psi_h(1/(2|q|))$ by $\Psi_{h_-}(x_-)$ with $x_-$ rounded down from $1/(2|q|_+)$. Since $P^2\ge0$, the integral of the replacement is a lower bound. The recorded upper endpoint belongs to this substitute. At a zero residual the product vanishes. Only the lower endpoint of this substitute is used. The $Y$ term uses the bound for $v\Psi_h(v)$ near zero. The wall is integrated as a single expression by replacing $b_0$ inside $I$ with $b_0+d(1+jm^2k)$.
\subt{Arithmetic assumptions}
The original calculation uses binary64 basic operations and square root rounded to nearest, gradual underflow, correctly rounded parsing, and no contraction or reassociation. Move each bounding result one representable value outward, including at zero. Products use all four corners. Ordinary floating powers propose trial points only. Each exponent endpoint is dyadic with denominator dividing $1024$. Repeated squaring and outward square roots suffice, with the exponent order reversed for bases below one. Thus the entire real degree interval is enclosed.
 
For the logarithm write the input as $2^k u$, $1\le u<2$. For $v=(u-1)/(u+1)$ use
\[
 0\le\log u-2\sum_{i=0}^{12}\frac{v^{2i+1}}{2i+1}
 \le\frac{2v^{27}}{27(1-v^2)} .
\]
The binary enclosure of $\log2$ is checked by the same series at $1/3$ in exact arithmetic through degree 49, including its geometric tail.

\partsec{Finite certificate and replay}

\noindent The parameter cover uses eight equal intervals in $[2,3]$. On each interval start with these closed subdivisions, sharing endpoints.
\begin{itemize}\setlength{\itemsep}{1pt}
\item Band and wall use the knots $0,1/8,2/8,\ldots,6/8,1,5/4,3/2,7/4,2$. Split $v$ at $1/2$ in the band. The wall fixes $v=1$.
\item Free uses $2,5/2,3,4,6,8,16,32,64,128,256,2^{10},2^{12},2^{16},2^{20},2^{24},2^{28},2^{32},2^{36}$ and the full interval $0\le z\le3/4$.
\end{itemize}
This gives $8(22+11+18)=408$ initial boxes. Every leaf must be recovered by recursive integer midpoint cuts on a $2^{-16}$ grid. The maximum depth is 11. Each half-edge has $n$ equal closed segments for the $n$ specified by the leaf. Raw sums omit the common factor $1/n$.
\subt{Which quantity is tested}
In band cells below $3/4$ use $2I_-/W_+>1/4096$. This compares with $m^2$ after division by $h$. On the wall require $(I-dW)_+<0$. For every other slope test use
\[
 \frac{2J_-}{(1+3m_+^2/2)\br{P^2}_+}\,\Theta>\frac1{4096}.
\]
When $m_+\le1$, $\Theta=1$ suffices since $B\le1$. Otherwise $m_-\ge1$. Take $i=\lfloor16/(p_+-1)\rfloor$ and $\Theta=m_-2^{-32}\lfloor 2^{32}m_-^{i/16}\rfloor$. Four integer square roots after initial downward rounding give the floor. The verifier tests $(\Theta/m_-)^{16}\le m_-^i$, so $\Theta\le m^\nu$. All postprocessing uses rational arithmetic on the hexadecimal outputs.
\begin{center}\small
\begin{tabular}{lrrr}
\toprule
Test & Boxes & Boundary segments & Strict lower bound\\\midrule
Band &5,500&4,721,664&0.00026067\\
Free &879&174,592&0.00025826\\
Wall &4,022&5,565,440&0.00000007525\\\midrule
Total &10,401&10,461,696&\\\bottomrule
\end{tabular}
\end{center}
The first two bounds exceed $1/4096=0.000244140625$. The wall row bounds the negative upper endpoint after division by $n$. Of the band leaves, 1,531 use $I$ and 3,969 use $J$. This establishes the finite tests and completes the proof of Lemma~\ref{lem:bounded}.

\sect{Arbitrarily high powers}\label{app:high}
\noindent We prove Lemma~\ref{lem:high} for $p\ge32$. Throughout this appendix write $D=em f$, $L=X-D$, $H=f(Y)$, $n=pm$ and $W=W_2$. The radial denominator of Section~\ref{sec:boundary} will always be written out if needed. In particular $D$ now denotes the scaled residual force. We use the three scale ranges and constants defined just before Lemma~\ref{lem:high}.
\partsec{A fixed interval in reciprocal degree}

\noindent In the first range use
\[
 u=1/j,\quad r=1/p=u/(1+u),\quad
 0<u\le1/31<17/512,\quad e=1+\theta C n^2/g,\quad 0\le\theta\le1 .
\]
The interval calculation encloses all admissible positive $u$, even in boxes touching zero. On $q>0,\ Y\ge0$, write $v=q^{p-1}$, so that
\[
 q=v^u,\quad D=en v/2,\quad L=X-D,\quad Y=q-r nL,\quad w=-nL/q.
\]
Use $P_t(w)=(1+rw)_+^{p-t}$, where $a_+=\max(0,a)$. For $v>0$ solve
\[
 X^2+D^2/e+v q[1+P_0(w)]=1. \tag{A}
\]
This is $G=1$ with $Y$ replaced by its positive part in the power cost. The left side increases strictly in $v$ because $q,D,Y$ increase. Every actual point on this arc satisfies (A). One can equally solve for $D$ by using $v=2D/(en)$.
\subt{Coverage in the horizontal coordinate}
For $X\le0$ the arc starts in $q$ at $q=0$ with $Y=-mX$. For $X\ge0$ it starts at $Y=0$, where the trial residual $mX$ suffices. In either case a point exists if $X^2+m^p<1$. The supplied mesh has $K\le512$. Outside the two end cells $1-X^2\ge 1/K$, whereas $m^p\le(5/8)^{32}<1/16384$. Include zero as a possible integrand in those cells. On the arc let $B=1/(1+P_1(w))$. Since $G_Y=2f/B$, the densities in $\dd X$ are
\[
 \Phi:\ LB,\qquad W:\ (p/4)v B .
\]
In particular the direct wall density for $\Phi-mW\dot{\bar e}$ is $(L-nv\dot{\bar e}/4)B$. For $4<n\le20$ divide these flux and wall expressions by $n^3$.
\subt{The omitted arc for the direct form}
On $q>0,\ Y<0$, we have $X>0$, $0<q\le m+Y$, $-m<Y<0$ and $0<L\le X$. Integrate in $Y$ using $G_X=2(X+D/e)>0$. The contribution to $\Phi$ lies between zero and
\[
 \int_{-m}^0 a(m+Y)^{p-1}\dd Y=m^p/2.
\]
The wall contribution is at most this value as the correction is nonpositive. The direct band test uses zero as its lower allowance. For the wall, the upper error after normalization satisfies
\[
 \frac{m^p}{2n^3}\le\frac{(n/32)^{32}}{2n^3}\le\frac{(5/8)^{32}}{2\cdot20^3}<2^{-35}.
\]

\partsec{Cancellation at the small end}

\noindent For $0<n\le4$ use a globally equivalent flux integral before splitting the level into arcs. The divergence-free field $\phi(s)(1,-m)$ for odd $\phi$ gives $\br{\phi(s)(X-mH)}=0$ by the divergence theorem. Continuous odd functions follow by uniform approximation. Thus $F=m^2\br{f(H-e f)}$. Write $c=\theta C/g$, $k=f'(q)$ and
\[
 H=f-mkL+m^2 R L^2,\quad
 R=\int_0^1(1-t)f''(q+t(Y-q))\dd t .
\]
For $\Delta=H-e f$, the identity $L=X-mH+m\Delta$ gives
\[
 (1+m^2 k)\Delta=-mk(X-mH)+m^2(R L^2-p^2 c f).
\]
After multiplication by $f/(1+m^2 k)$ the first term integrates to zero. It has an odd multiplier depending only on $s$. Consequently
\[
 \frac{\Phi}{n^3}=\frac2{p^3}\br{\frac{f}{1+m^2 k}(R L^2-p^2 c f)} .
\]
\subt{Bounded density}
On the nonnegative arc let $J=\int_0^1(1-t)P_3(tw)\dd t$. Substituting $f=pv/2$ and $R/f=j(j-1)J/q^2$ gives the density
\[
 \boxed{\displaystyle
 \frac{(1-r)(1-2r)L^2 v^{1-2u}B J-cvB}
 {2[1+(1-r)n^2 v^{1-u}/2]}.}
\]
For the wall subtract $dvB/2$. Even at $q=0$ the enclosure $0\le BJ\le1/2$ suffices, since $P_3(tw)\le\max(1,P_1(w))$. When $q$ is bounded away from zero use convexity of the truncated power, Jensen's inequality with mean $1/3$, and the four equal secants to obtain
\[
 \frac{P_3(w/3)}2\le J\le
 \frac{11+18P_3(w/4)+12P_3(w/2)+6P_3(3w/4)+P_3(w)}{96}.
\]
\subt{The omitted arc for this form}
On $q>0,\ Y<0$ we have $m\le1/8$, $|Y|,q\le m$, $X>1/2$ by the $Y+mX$ trial, $0<L\le1$, $|R|\le p^3m^{p-3}/4$ and $f\le p m^{p-1}/2$. Use $1/G_X\le1$ and integrate over length at most $m$. Including the possible wall correction $2dW/p$, the absolute error is at most $p m^{2p-3}\le32/8^{61}<2^{-80}$, since $c,d\le1/8$.

\partsec{Integer verification of the compact range}

\noindent For $t=0,1,3$ use
\[
 P_t(w)=\left(1+\frac{(1-tr)w}{p-t}\right)_+^{p-t}.
\]
The function $(1+z/k)_+^k$ is increasing in $z$ and nondecreasing in $k>0$. On the positive branch its logarithmic derivative in $k$ is $\log(1+z/k)-z/(k+z)\ge0$. Round $p-t=1/u+1-t$ to the enclosing integers. At an unbounded upper exponent, use $\exp z\le (1-z/65536)^{-65536}$ for $z\le48$ and the infinite upper bound beyond. Powers $v^u,v^{1-u},v^{1-2u}$ are enclosed by successive square roots for dyadic endpoints, reversing exponent order for bases below one.
 
The verifier rounds interval endpoints outward on a $2^{-80}$ grid by integer division and integer square roots. For each segment two 24-bit integers divided by $2^{23}$ propose a bracket in $[0,1]$ for $v$ or, after multiplication by four, in $[0,4]$ for $D$. The latter bound follows from $D^2\le e\le\bar e(20)<16$. The outer endpoints are valid by range, and all other bracket endpoints are tested before use. Every interior trial is checked against (A), upper residual at the lower trial and lower residual at the upper trial. Intersect with $0\le v\le1$. For $L<0$ use $w\ge-nL$, and in direct cells use $B=v/(v+Y^{p-1})\le v/(v+Y^p)$ with $Y^p=1-X^2-D^2/e-vq$.
\subt{Exact cover}
Start with $0\le u\le17/512$, split $\theta$ at $1/2$ for the band, and fix $\theta=1$ for the wall. The $n$ knots are the half-integers from zero to four, then $5,6,7,8,10,12,14,16,18,20$. All 54 initial boxes are recovered by integer midpoint splits on a $2^{-15}$ grid. Each leaf uses $2K$ equal intervals of width $1/K$ on $[-1,1]$.
\begin{center}\small
\begin{tabular}{lrrr}
\toprule
Test & Boxes & Segments & Lower margin after errors\\ \midrule
Band, small &452&188,032&$3.6180\cdot10^{-7}$\\
Band, direct &160&73,728&$2.4488\cdot10^{-7}$\\
Wall, small &330&87,296&$4.5380\cdot10^{-5}$\\
Wall, direct &59&26,112&$1.8267\cdot10^{-9}$\\ \midrule
Total &1,001&375,168&\\\bottomrule
\end{tabular}
\end{center}
The band column bounds $\Phi/n^3$ from below, exceeding $2^{-22}$. The wall column bounds the negative normalized wall expression. Within the verification directory, \texttt{E65/verify.py} checks the cover, all brackets, interval sums and final comparisons without executing the proposal generator.

\partsec{An area comparison for all larger scales}

\noindent Let $n=pm\ge20$ and put $A_b=|\{X^2+|Y|^p\le1\}|$. Here $\A=2^{-1/p} A_b$. With $R(y)=\sqrt{1-y^p}$ for $0\le y\le1$, we have
\[
 \frac{p(A_b-\A)}4=p(1-2^{-1/p})\int_0^1R(y)\dd y
 >\frac23\left(\frac{32}{33}\right)^2 .
\]
Indeed $\int R\ge p/(p+1)$ and $1-\exp(-x)\ge x/(1+x)$, with $2/3<\log2<1$.
\subt{A trial residual}
Take $e=4n$, $Q=n^{-2/p}$. At $y=|Y|$ and $|X|\le R(y)$ one can either use the residual $s$ itself or clip it to $[-Q,Q]$. Since $1-Q\le2\log n/p$, the last cost is bounded by
\[
 J_b(s)\le\min\left\{(y+m)^p,\ \frac1{n^2}+
       \frac{(1+2\log n/n)^2}{4n}\right\}
 \le \min\{(y+m)^p,K\}=k(y),\quad K=\frac{189}{400n}.
\]
Here $\log20<3$ and $(\log n)/n$ decreases on this range. All points with $|X|\le\sqrt{R(y)^2-k(y)}$ are feasible whenever the radicand is nonnegative. Thus
\[
 \frac{A_b-A(m,4n)}4\le\int_0^1\frac{k(y)}{R(y)}\dd y.
\]
The inequality remains valid for empty sections by bounding the loss by $R(y)$ there.
\subt{Localizing the loss}
Split the last integral into $\int k$ and $\int k(1/R-1)$. Integrating the power up to $K^{1/p}$ in $y+m$ gives
\[
 \int_0^1 k(y)\dd y\le K\left(m+1-K^{1/p}+\frac1{p+1}\right).
\]
Also $p\int_0^1(1/R-1)\dd y\le\int_0^1[(1-z)^{-1/2}-1]\dd z/z=\log4$ by $z=y^p$. Since $\log(400/189)<4/5$ and $\log4<7/5$,
\[
 \frac{p(A_b-A(m,4n))}{4}\le
 \frac{189}{400}\left(1+\frac{\log n+13/4}{n}\right)
 \le\frac{189}{400}\left(1+\frac{25}{80}\right)
 <\frac23\left(\frac{32}{33}\right)^2 .
\]
This establishes $A(m,4n)>\A$ without a restriction on the size of $m$.

\partsec{A positive arc with explicit length}

\noindent Assume $n\ge20$, $m\le8$, $1\le e\le4n$. The signed quantity to estimate is
\[
 \mathcal P=2e\br{f L}.
\]
On $q>0$, write $q=(2D/(en))^{1/j}$ and change coordinates from $(X,Y)$ to $(L,D)$, so $X=D+L$, $Y=q-mL$. The absolute Jacobian is $m(1+\gamma)$ with $\gamma=q'(D)/m$. The level equation becomes
\[
 G=(D+L)^2+D^2/e+q^p+|q-mL|^p=1 .
\]
Where $L\ge0$, $|Y|\le q$, the derivative in $D$ at fixed $L$ is
\[
 2[X+D/e+(D/e)(1+H/f)\gamma]>0 .
\]
Consequently the positive arc contributes in $\dd L$ the density
\[
 \frac{D L(1+\gamma)}{X+D/e+(D/e)(1+H/f)\gamma}
 \ \ge\ \frac{D L}{X+D/e}.
\]
Indeed $H/f\le1$ and $D/e\le X$. This change of density follows by integrating across the regular level in the new coordinates.
\subt{Selecting an arc}
Fix a row with $n\ge n_0$, $e\ge a_0\ge1$. Choose $x_0,H_0$ with
\[
 x_0^2\le\frac{1-4/(a_0n_0)}{1+1/a_0},\quad
 x_0-H_0\ge3/100,\quad mH_0\le6/5,\quad H_0>0.
\]
At $0\le L\le H_0$, take $x_0-L\le D\le1-L$. Then $D\ge3/100$ and
\[
 q^j\ge\frac{6/100}{256p^2}\ge(3/5)^{p-1}.
\]
The last comparison holds at $32$ and $p^2(3/5)^{p-1}$ decreases thereafter. Here $en\le4n^2\le256p^2$. Since $0\le mL\le6/5\le2q$, we have $|Y|=|q-mL|\le q$ throughout. At $D=x_0-L$ both powers together cost at most $2q^p\le4/(a_0n_0)$, so $G\le1$. At $D=1-L$ we have $G\ge1$. Strict increase supplies the entire arc. As $D/(X+D/e)$ increases in $X$ for fixed $L$ and in $e$, this proves
\[
 \boxed{\displaystyle \mathcal P_+\ge\int_0^{H_0}
   L\,\frac{x_0-L}{x_0+(x_0-L)/a_0}\dd L.}
\]
All other positive boundary contributions may be discarded.

\partsec{Bounding the whole negative arc}

\noindent Still on $q>0$, a negative contribution has $\delta=-L=D-X>0$ and $1\ge Y=q+m\delta>q>0$. Here $G_Y>0$, so for each $X$ there is at most one such point by convexity. The magnitude density in $\dd X$ satisfies, with $\kappa=31/32$,
\[
 \frac{e\delta}{1+(Y/q)^j}
 \le\min\left\{e\delta\exp(-\kappa n\delta),\frac{2D\delta}{nY^p}\right\},
 \qquad
 \delta\le\frac{\log(en/(2D))}{\kappa n}.
\]
Use $\log(Y/q)\ge Y-q$, $q^j=2D/(en)$ and $m\delta\le1-q\le-\log q$. Here $t$ in the following integration cuts is a local horizontal coordinate, independent of the physical budget.
 
For a row let $n\ge n_0$, $a_0\le e\le b(n)$ with $b(n)$ constant or $4n$. Write $b_0=b(n_0)$ and $\ell(z)=\log(b_0n_0/(2z))/(\kappa n_0)$. If $D\ge z$ for either cut $z$ below, then $\delta\le\ell(z)$ since $\log(b(n)n/(2z))/n$ decreases. The arguments at $n_0$ exceed $9$.
\subt{Left of zero}
Put $h=T/(\kappa n_0)$ with $T\ge1$. On $X<0$ split at $\delta=T/(\kappa n)$. Below the cut, $-h\le X<0$, $D\le X+h$ and $X^2+D^2/e\le h^2$ since $D-X\le h$. Hence $Y^p\ge c_0=1-h^2-2h/(a_0 n_0)$. Above the cut, use the exponential bound at $\max(-X,T/(\kappa n))$ and extend the integral to $X=-\infty$. This gives the upper bound
\[
 N_1=\frac{h^3}{n_0 c_0}+\frac{b_0(T^2+T+1)\exp(-T)}{(\kappa n_0)^2}.
\]
\subt{From zero to a cut $t$}
Let $u_0=\max(d_0,\ell(d_0))$ with $d_0>0$. If $D<d_0$ then $\delta<d_0$, otherwise $\delta\le\ell(d_0)$. Thus $D\le X+u_0$ and $q^p\le2D/(en)$. The loss here is bounded by
\[
 N_2=\int_0^t\frac{2u_0(s+u_0)}{n_0[1-s^2-((s+u_0)^2+2(s+u_0)/n_0)/a_0]}\dd s .
\]

\partsec{A rational table for the intermediate range}

\subt{From the cut to one}
On $X\ge t>0$ use $Y$ as coordinate since $G_X>0$. There is at most one such point per $Y$. With $q_0=(2t/(en))^{1/j}$, one has $q\ge q_0$ and $(1-q_0)/m\le\ell(t)$. The magnitude density in $\dd Y$ is
\[
 \frac{D(Y-q)}{m^2(X+D/e)}
 \le\frac{Y-q_0}{m^2}\left(1+\frac{Y-q_0}{mt}\right).
\]
Integrating from $q_0$ to one gives $N_3=\ell(t)^2/2+\ell(t)^3/(3t)$ as an upper bound. This exhausts the negative part.
\subt{All choices of constants}
Use the Cartesian product of the following two tables. In the first row range the lower bound $n\ge20$ is a hypothesis. In the other rows use $n\ge32m$. For each pair put
\[
 H_0=\min(H_{\rm cap},6/(5m_{\rm max})),\qquad
 x_0=10^{-6}\left\lfloor10^6\sqrt{\frac{1-4/(a_0n_0)}{1+1/a_0}}\right\rfloor .
\]
\begin{center}\small
\begin{tabular}{lrr}
\toprule
Scale $m$ & $n_0$ & Lower bound on $\mathcal P$ across five rows\\ \midrule
$(0,3/2]$ &20&0.006104\\
$[3/2,5/2]$ &48&0.031027\\
$[5/2,4]$ &80&0.015410\\
$[4,8]$ &128&0.003822\\ \bottomrule
\end{tabular}

\medskip
\begin{tabular}{rrrrrr}
\toprule
$a_0$ & $b(n)$ & $T$ & $5n_0 d_0$ & $t$ & $H_{\rm cap}$\\\midrule
1&2&6&23&0.5&0.6\\
2&4&6&27&0.5&0.7\\
4&8&7&31&0.5&0.8\\
8&16&7&34&0.6&0.8\\
16&$4n$&8&40&0.6&0.8\\\bottomrule
\end{tabular}
\end{center}
The script \texttt{outer.py} uses 128 equal intervals for each integral. In the positive term use left $L$ and the right endpoint in the decreasing ratio. In $N_2$ use right endpoints since the numerator increases and the positive denominator decreases. The script checks all denominator and arc hypotheses. Upper logarithms are obtained by finding rational $y$ with $\sum_{k=0}^{48}y^k/k!$ greater than the argument. The same positive polynomial at $T$ bounds $\exp(-T)$ from above by its reciprocal. All 20 lower margins exceed $1/512$.

\partsec{The large-scale tail}

\noindent Let $m\ge8$, $1\le e\le p$. Applying the divergence theorem to $(Y,0)$ gives $\br{Y(X+mf)}=0$. Substitute $mX=q-Y+em^2 f$ to obtain
\[
 (1+e)m^2 F=\br{(1+1/e)m D q+Yq-Y^2}.
\]
The first term is nonnegative everywhere. We will integrate it on a specific arc and bound the other two on the entire level.
\subt{The positive part}
Fix $-4/5\le Y\le4/5$. At $X=3/5$ the zero residual trial costs at most
\[
 (3/5)^2+(4/5)^{32}+(3/5+1/10)^2<1 .
\]
The positive endpoint therefore has $X>3/5$, $q>0$ and
\[
 D=X+(Y-q)/m\ge3/8,\qquad
 q\ge(3/(4p^2m))^{1/j}\ge(3/4)m^{-1/j}.
\]
The last inequality follows at $p=32$ and then by decrease of $p^2(3/4)^{p-1}$. On this arc
\[
 \frac{(1+1/e)D}{X+D/e}
 =1+\frac{Y-q}{m(X+D/e)}\ \ge\ 1-\frac{1-Y}{(3/5)m}.
\]
Use $\dd Y/[2(X+D/e)]$ as the level weight on $q>0$. Integration keeps the linear dependence on $Y$. It gives
\[
 \br{(1+1/e)m D q}\ge
 (4/5)(3/4)(1-5/24)m^{1-1/j}=\tfrac{19}{40}m^{1-1/j}.
\]
\subt{The full negative allowance}
On the four half-edges in Section~\ref{sec:boundary} the weights are at most $1/2$. Two have $|Y|\le z$ and two have $|Y|\le1$. Hence
\[
 \br{Y^2-Yq}\le\br{Y^2+|Y|}
 \le 1/3+1/2+2=17/6 .
\]
As $m^{1-1/j}\ge8^{30/31}>7$, subtraction leaves a coefficient at least $19/40-17/42>1/16$. This is precisely part 3 of Lemma~\ref{lem:high}. The bound uses both pairs of half-edges for the negative allowance.

The compact verification, arc comparisons and last tail bound prove the three parts of Lemma~\ref{lem:high}. The common endpoint $p=32$ is included also in Appendix~\ref{app:middle}.

\sect{A second evaluation of the finite inequalities}\label{app:second}
\noindent A second calculation starts with the parameter covers and recomputes the boundary integrals of Appendices~\ref{app:middle} and~\ref{app:low}. It reads no interval sums from the binary64 calculation. The two programs share the formulas, parameter subdivisions and boundary meshes. Agreement tests the arithmetic and implementation of the enclosures. A common error in the reduction to these integrals could survive this test.

\partsec{Directed dyadic arithmetic}
The representation in \texttt{integer/dyadic.hpp} is zero or $a2^b$ with integer $2^{52}\le |a|<2^{53}$ and $|b|\le4096$. Grid coordinates are loaded as integers. All rounding directions below refer to the desired endpoint of the real result.

\subt{Addition and products}
For addition, order exponents $b\ge d$. In units of $2^{b-4}$ add $16a$ to the directed integer rounding of $16c/2^{b-d}$ for the second summand $c2^d$. Capping the shift at $62$ is exact for this purpose since $|16c|<2^{57}$. The sum fits a signed 64-bit integer. Normalization uses a second rounding in the same direction, so cancellation preserves the enclosure. Signed right shift in C++20 gives the floor, and negation gives the corresponding ceiling.

Multiplication uses the unsigned product of the magnitudes. Division by a positive number shifts the numerator magnitude by $52$ or $53$ bits before integer division. These operations need at most $106$ bits. A nonzero remainder causes a unit increment precisely when the magnitude should be rounded up. A carry of $2^{53}$ is normalized exactly. Interval multiplication selects the appropriate corners by sign, and intersection requires a nonempty result.

\subt{Roots, powers and proposals}
For $a>0$ take $s=52+(b\bmod2)$. A floating estimate proposes an integer $k$, which is adjusted and accepted only if
\[
 k^2\le a2^s<(k+1)^2.
\]
The lower square root is $k2^{(b-s)/2}$, with an increment in $k$ for the upper bound unless equality holds. All three integers in the test fit unsigned 128-bit arithmetic. Repeated square roots and multiplications enclose each dyadic power as in Appendix~\ref{app:middle}.

Radius and inverse proposals are decoded as exact dyadics and subjected to the supporting, feasibility or residual tests. A clipped endpoint uses its prior analytic bound. Floating estimates also choose between valid enclosures, for instance whether to intersect a divided difference with its rough bound. The sign tests only see dyadic endpoints. This path still uses a binary64 platform, C++20 and the compiler extension for unsigned 128-bit integers. Correct rounding of the trial powers is unnecessary.

\partsec{Endpoint checks and results}
For the logarithm in Appendix~\ref{app:low}, the second evaluator writes $x=2^k u$, $1\le u<2$, and uses the odd series through degree $29$ in $v=(u-1)/(u+1)$. The omitted part is between zero and $2v^{31}/[31(1-v^2)]$. The enclosure of $\log 2$ is checked by rational summation through degree $49$ at $1/3$. For $0\le x\le2^{-34}$ use $-\sqrt{x}\le x\Psi_h(x)\le0$. The single-sided substitution for $J$ is retained. Only its lower endpoint enters the comparison.

\subt{Bounded degrees}
The driver \texttt{integer/run.py} regenerates the $3,929$ initial boxes from integer knots and checks their partitions by midpoint cuts, trying the axes in reverse order. For each leaf it reads pairs of signed mantissas and exponents and compares the resulting rational numbers with the required thresholds. The test for $m\ge1$ in Appendix~\ref{app:middle} can use $k=\lfloor\lfloor\log_2 m_-\rfloor/(p_+-1)\rfloor$, computed by bit lengths. In Appendix~\ref{app:low} the sixteenth root is checked against both adjacent grid points.

The following strict lower bounds are rounded down from the second computation. The band and free columns report normalized rates in the respective appendix conventions. Both must exceed $1/4096=0.000244140625$. The last column bounds the negative upper endpoint in the selected wall normalization and only has to exceed zero.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Range & Band & Free & Wall\\ \midrule
$2<p\le3$ & $0.00026138$ & $0.00025826$ & $7.525\cdot10^{-8}$\\
$3\le p\le32$ & $0.00024868$ & $0.00024456$ & $1.0894\cdot10^{-7}$\\
\bottomrule
\end{tabular}
\end{center}
All $102,595$ leaves and $89,282,112$ boundary intervals were reevaluated. The narrowest normalized rate margin in this run is in the free test for $3\le p\le32$. Even the displayed lower bound exceeds the target by $0.000000419375$. These are enclosures over whole boxes. They give no estimate of the optimal constant.

\subt{Unbounded degrees}
For Appendix~\ref{app:high}, the second driver uses the same Python evaluator with endpoint spacing changed from $2^{-80}$ to $2^{-112}$. All $375,168$ bracket pairs on $1,001$ leaves are processed again. The analytic allowances $2^{-80}$ and $2^{-35}$ for the omitted arc are unchanged. The four strict lower bounds in that appendix continue to hold. In particular, in the direct wall test the lower bound on
\[
 -\frac{\Phi-mW\dot{\bar e}}{n^3}
\]
exceeds $1.8267\cdot10^{-9}$ after the allowance. Separately, changing the two integral sums in each of the $20$ outer comparisons from $128$ to $256$ subdivisions gives a minimum rational lower bound $3845879/10^9>1/512$. These are precision and subdivision checks of the original algorithm.

\subt{Scope of the diagnostics}
A deterministic set of $5,945$ interval pairs tests addition, subtraction, multiplication, division by a strictly positive interval, squaring and the square root of an absolute value against rational endpoint comparisons. The resulting $35,670$ checks run with undefined-behavior sanitization for this diagnostic executable. They supplement the arithmetic argument. Neither these tests nor agreement between implementations establishes formal correctness.

\clearpage
\sect{A horizontal-section proof of the quartic reversal}\label{app:slices}
\noindent We give a second certificate for Proposition~\ref{prop:quartic}. It enlarges the certified rectangle and avoids the sector and square partitions of Section~\ref{sec:example}. Write $C=U(1)$ and continue to use the two added squares in $\V_2$.

\begin{proposition}\label{prop:slice}
For $p=4$ and $11/8\le e\le25/18$,
\[
 \frac{V(1,e)}{C}<0.998554107,\qquad
 \frac{\V_2(1,e)}{\U_2(1)}>1.001269128 .
\]
Throughout $0.995\le t\le1.00169$, both $V(t,e)<U(t)$ and $\V_2(t,e)>\U_2(t)$ hold.
\end{proposition}
\begin{proof}
At a fixed $y$ define $w(y)$ to be the length of $\{x:E_e(x,y)\le1\}$ and $h(y)=\int(1-E_e(x,y))_+\dd x$. At each level the horizontal length is even by central symmetry and concave on its support by convexity of the sublevel set. Indeed, interpolating two section intervals gives an interval contained in the intermediate section. Extending by zero makes the length nonincreasing on $y\ge0$. Integration over levels from zero to one gives the same monotonicity for $h$. Hence left sums bound $2\int_0^1 w(y)\dd y$ from above and right sums bound $2\int_0^1 h(y)\dd y$ from below. The first integral equals $V(1,e)$, and the second equals $\V_2(1,e)/\pi$.

Use $N=2^{16}$ equal intervals in $y$, and for fixed $y=i/N$ change variables to the residual $q$ by
\[
 x=q+2eq^3-y,\qquad G(q)=x^2+y^4+q^4+4eq^6,\qquad
 G'(q)=2(1+6eq^2)(q+2(e+1)q^3-y).
\]
Thus $x$ increases strictly. The minimizer $q_0\ge0$ is the unique root of $q_0+2(e+1)q_0^3=y$, and $G(q_0)=y^4+q_0^4+4(e+1)q_0^6$. On the grid of spacing $2^{-35}$ bracket $q_0$ by consecutive points using integer comparisons. At the lower point $l$, either $G(l)\le1$ or the verifier requires $y^4+l^4+4(e+1)l^6>1$. The latter bounds the minimum from below, proving that this and all subsequent sections are empty.

In a nonempty section, bisect from $l$ to each of $-1,1$ until adjacent feasible and infeasible grid points bracket each end. For $e=25/18$ take the outer difference in $x$ to bound $w$. For $e=11/8$ use the inner endpoints and integrate the polynomial $(1-G(q))(1+6eq^2)$ exactly between them to bound $h$ from below. Its degree is at most eight. Each of the $62,927$ nonzero lower contributions is evaluated by a polynomial primitive and checked against a nine-point closed quadrature formula. For the latter, the script verifies the nine moment identities
\[
 (d+1)\sum_{i=0}^8 w_i i^d=8^d\sum_{i=0}^8 w_i,\qquad 0\le d\le8,
\]
and uses the factored integrand at the equally spaced nodes. This comparison is exact by linearity, including the rescaling to the inner interval.

For the reference length $2\sqrt{(1-2y^4)_+}$ use integer square roots and both sums to bracket $C$. The corresponding lifted reference is $4\pi C/7$.

The integer comparisons in \texttt{verification/slices.py} give the stated ratio bounds by monotonicity in $e$. With $x_0,y_0$ the two displayed decimal bounds and $a=0.995$, $b=1.00169$, the dilation argument of Section~\ref{sec:example} applies since
\[
 x_0^4\max(a^{-1},b)<1<y_0^4\min(a,b^{-3}).
\]
\end{proof}

\clearpage

\sect{A convex example with three crossings}\label{app:abel}
\noindent Convexity and a single transverse crossing alone do not suffice for Section~\ref{sec:transfer}. We demonstrate this with radial costs outside the family \eqref{eq:model}.
\begin{proposition}\label{prop:abel}
There are two coercive, strictly convex $C^1$ costs on $\R^2$, both zero at the origin, whose sublevel areas cross only at $t=1$ among positive budgets. After adding $z^2$ to both costs, their sublevel volumes cross exactly at
\[
             t=7/4,\qquad 15/8,\qquad 35/16 .
\]
All four crossings are transverse.
\end{proposition}
\begin{proof}
On $0\le u\le3$ let
\[
 f(u)=u(1-u)(24u^2-100u+105),\qquad S(u)=u+10^{-6}f(u).
\]
For $u>3$ extend $f$ by its tangent $-126-369(u-3)$ and keep the same formula for $S$. The quadratic factor has discriminant $-80$. Thus $f$ is positive on $(0,1)$ and negative on $(1,\infty)$, with a simple zero at one.

\subt{Realizing the prescribed difference by convex costs}
On $[0,3]$, summing absolute monomial bounds gives $|f|\le7452$, $|f'|\le7275$, and $|f''|\le5234$ on the polynomial piece. Hence $S'>0.99$, $S<4$ and $2SS''-(S')^2<0$ there. The affine continuation of $S$ has positive slope. Consequently $R=\sqrt S$ increases strictly and is strictly concave on $[0,\infty)$, with matching first derivatives at three. It maps this half-line onto itself.

For $x\in\R^2$ take $E_1(x)=R^{-1}(|x|)$ and $E_0(x)=|x|^2$. The inverse is strictly convex and increasing, so composing with the Euclidean norm gives a strictly convex function by the triangle inequality and its equality case. Also $E_1(x)=S^{-1}(|x|^2)$ is $C^1$ even at zero. The sublevel disks have squared radii $S(t)$ and $t$. Their area difference is $\pi\,10^{-6}f(t)$.

\subt{The extra square}
Integrating first in $z$ yields the volume difference $\pi\,10^{-6} I(t)$, with
\[
 I(t)=\int_0^t\frac{f(u)}{\sqrt{t-u}}\dd u
 =\frac{4t^{3/2}}{105}(7-4t)(15-8t)(35-16t)\qquad (0<t\le3).
\]
Indeed use $u=t(1-v^2)$ and integrate the four monomials $105u-205u^2+124u^3-24u^4$. The three factors have distinct positive roots below three.

For $t\ge3$ the positive part contributes at most $105/(6\sqrt{t-1})$, since the quadratic factor is at most $105$ on $[0,1]$. On $[5/2,3]$ that factor is increasing from $5$, so $f\le-75/4$ there and on the continuation. The magnitude contributed by $[5/2,t]$ alone is at least $(75/2)\sqrt{t-5/2}$. This exceeds the positive bound at three and thereafter. Hence $I(t)<0$ on the remaining half-line.
\end{proof}
\subt{Comparison with an Abel zero-count assertion}
On $(0,3)$ this polynomial $f$ also gives a counterexample to the upper bound in \cite[Thm.~2.1, p.~9]{Wang} as stated in version 1. It is continuous and integrable, and the operator of \cite[eq.~(2.1)]{Wang} gives $A(f)=I/\sqrt{\pi}$. Thus $f$ has one zero and $A(f)$ has three. In fact $A^2(f)(t)=\int_0^t f(u)\dd u$ has exactly one positive zero in this interval. It increases up to one, then decreases to $-279/10$ at three. The semigroup identity therefore allows the successive counts $1,3,1$. An increase on one application need not recur on the next. This observation concerns only the stated operator bound. It draws no conclusion about any particular potential system.

\end{document}